\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\let\ge\geqslant
\let\le\leqslant
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\title[Splat singularities and stability in 2D ideal MHD]{Finite-time splat singularities and stability for two-dimensional free-boundary incompressible ideal magnetohydrodynamics}

\author{Chengchun Hao}
\address{State Key Laboratory of Mathematical Sciences, Academy of Mathematics and Systems
	Science, Chinese Academy of Sciences, Beijing 100190, China
	\and
	School of Mathematical Sciences, University of Chinese Academy of Sciences, Beijing 100049, China}
\email{hcc@amss.ac.cn}

\begin{document}

\begin{abstract}
We construct finite-time splat singularities and establish quantitative
opening stability for two-dimensional free-boundary incompressible ideal
magnetohydrodynamics (MHD) with a fixed lower wall, a field-free vacuum,
and no surface tension. Given integers $r\ge4$ and a $C^{r+3}$ immersed
terminal annulus carrying divergence-free $H^r$ fields with nonvanishing
magnetic field and opposing boundary velocities jumping strictly inward
along a closed arc (including both endpoints), there exists an $H^r$
solution on embedded domains for $0\le t<T$ developing arc contact at
$t=T$. In material coordinates, the free boundary converges in
$H^{r+1/2}$ with linear gap closure up to both endpoints, the velocity,
magnetic field, and total pressure converge strongly in $H^r$, the
magnetic field stays uniformly nonzero, and the limiting pressure lies in
$H^{r+1}$, without any Taylor sign condition.

We solve backward on a fixed strip using magnetic coordinates
$B_0=\mu(\psi)\partial_\theta X_0$ allowing nonconstant field-line
periods, combining div--curl normal recovery, a two-sided energy
estimate for strong $H^r$ continuity, variable-frequency transport
bounds, and a collar wall correction giving an $H^{r-1}$ contraction.
For flux-preserving $C^{r+2}$-close embedded approximations
($\eta_j\to0$), solutions exist on a gap-independent interval and
converge at rate $O(\eta_j)$ in $H^{r-1}$ and $O(\eta_j^\delta)$ in
$H^{r-\delta}$ ($0<\delta<1$) for charts, fields, and pressures,
$O(\eta_j)$ in $C^1([0,T])$ for normal intersection distances, and
$O(\eta_j)$ in $H^{r+1}$ for terminal pressure.
\end{abstract}

\maketitle

\section{Introduction}

In free-boundary fluid mechanics, a moving fluid interface can lose
global injectivity in finite time while its local parameterizations and
the interior fields retain full regularity. An isolated point of
self-contact is called a \emph{splash} singularity, whereas
self-contact along an arc or surface of positive measure is called a
\emph{splat} singularity. This paper investigates finite-time splat
formation for the two-dimensional incompressible ideal
magnetohydrodynamic (MHD) equations in a periodic channel bounded below
by a smooth fixed wall and above by a free boundary bordering a
field-free vacuum without surface tension.

\subsection{Equations and boundary conditions}
\label{S:equations}

Write $\mathbb S^1=\mathbb R/(2\pi\mathbb Z)$ and let $\Omega(t)$ be a fluid annulus in the periodic channel $\mathbb S^1\times\mathbb R$, bounded below by a smooth fixed wall $\Gamma_w$ and above by a free curve $\Gamma_f(t)$. With unit density and magnetic permeability normalized to one, the velocity $u$, magnetic field $b$, and total pressure $p=p_{\mathrm{fluid}}+\tfrac12|b|^2$ satisfy
\begin{equation}
	\begin{aligned}
		\partial_t u+u\cdot\nabla u&=b\cdot\nabla b-\nabla p,\\
		\partial_t b+u\cdot\nabla b&=b\cdot\nabla u,\\
		\operatorname{div}u&=\operatorname{div}b=0
	\end{aligned}
	\qquad\text{in }\Omega(t).
	\label{e:physical-mhd}
\end{equation}
For a unit normal $n$ at either boundary, the kinematic, magnetic, and dynamic boundary conditions are
\begin{equation}
	\begin{aligned}
		V_n=u\cdot n,\qquad b\cdot n=0,\qquad p=0
		&\quad\text{on }\Gamma_f(t),\\
		u\cdot n=b\cdot n=0 &\quad\text{on }\Gamma_w,
	\end{aligned}
	\label{e:physical-bc}
\end{equation}
where $V_n$ is the normal speed of $\Gamma_f(t)$ in the direction $n$, the exterior vacuum is field-free, and surface tension is absent. On $\Gamma_w$, choose $n$ pointing into the plasma, let $\tau$ be a unit tangent vector, and write $\partial_\tau\tau=\kappa n$ for the signed curvature (with $\partial_\tau$ denoting arclength differentiation along $\Gamma_w$). Projecting the momentum equation onto $n$ gives
\begin{equation}
	\partial_n p=\kappa\bigl((b\cdot\tau)^2-(u\cdot\tau)^2\bigr)
	\qquad\text{on }\Gamma_w.
	\label{e:physical-wall-pressure}
\end{equation}

\subsection{Related results}

The well-posedness theory for free-boundary inviscid flows has long
centered on the Rayleigh--Taylor stability criterion, known as the
Taylor sign condition $-\partial_n p\ge c>0$ on the free surface
\cite{T50}. For water waves, where irrotationality and gravity
guarantee this sign condition, Wu proved local well-posedness in
Sobolev spaces in two and three dimensions \cite{W97,W99}. For general
incompressible free-boundary Euler flows with vorticity, Sobolev local
well-posedness under the Taylor sign condition was established by
Lindblad \cite{L05}, Coutand and Shkoller \cite{CS07}, and Shatah and
Zeng \cite{SZ08}.

Despite local well-posedness, finite-time self-intersection can occur
from smooth embedded initial data. Castro, C\'ordoba, Fefferman,
Gancedo, and G\'omez-Serrano constructed splash singularities for water
waves both without and with surface tension \cite{CCFGS12,CCFGS12b},
proved structural stability of the splash \cite{CCFGS14}, and
established both splash and splat singularities for the two-dimensional
free-boundary incompressible Euler equations \cite{CCFGS13}. Coutand
and Shkoller \cite{CS14} proved finite-time splash and splat formation
for three-dimensional free-surface Euler flows and later constructed
splash singularities for the free-surface Navier--Stokes equations
\cite{CS19}. On the other hand, replacing the vacuum by a second fluid
strongly restricts self-contact: splash singularities are excluded for
two-fluid irrotational interfaces under the regularity hypotheses of
Fefferman, Ionescu, and Lie \cite{FIL16}, and an analogous exclusion
holds for vortex sheets \cite{CS16}.

In incompressible ideal MHD, free-boundary stability depends subtly on
the interplay between the total pressure gradient and magnetic tension.
With a field-free vacuum and no surface tension, Hao and Luo
\cite{HL14} established a priori Sobolev estimates under the Taylor sign
condition on the total pressure and proved Hadamard ill-posedness near a
rotating disk solution when the Taylor sign condition fails \cite{HL20};
local well-posedness under the Taylor sign condition was proved by Gu
and Wang \cite{GW19} (see also the linearized analysis in \cite{HL21}).
With surface tension, a priori estimates, local well-posedness, and
zero-surface-tension limits were proved by Hao \cite{H17}, Luo and Zhang
\cite{LZ21}, Gu, Luo, and Zhang \cite{GLZ22,GLZ24}, and Hao and Yang
\cite{HY25}, while global well-posedness for free-interface inviscid
resistive MHD was obtained by Wang and Xin \cite{WX21}. When the vacuum
carries a magnetic field, non-collinearity between the plasma and vacuum
magnetic fields on the interface suppresses Rayleigh--Taylor
instabilities; this stabilizes the linearized and nonlinear
plasma--vacuum interface problems studied by Morando, Trakhinin, and
Trebeschi \cite{MTT14}, Secchi and Trakhinin \cite{ST14}, Sun, Wang,
and Zhang \cite{SWZ19}, and Liu and Luo \cite{LL26}.

Self-intersection singularities in free-boundary MHD have previously
been constructed in viscous or surface-tension-regularized settings or
for point contact. Hao and Yang \cite{HY24} and Hong, Luo, and Zhao
\cite{HLZ25} constructed finite-time splash singularities for
two- and three-dimensional viscous, non-resistive incompressible MHD,
respectively. For three-dimensional ideal MHD with surface tension,
Luo and Yang \cite{LY26} proved low-regularity a priori estimates, a
blow-up criterion, and finite-time self-intersection. In two
dimensions without surface tension, C\'ordoba, Enciso, and Hernandez
\cite{CEH25} constructed a glancing point-contact (``splash-squeeze'')
singularity in an analytic framework with a nontrivial vacuum magnetic
field; there the vacuum field enters weighted elliptic estimates in the
narrowing gap, and the initial conformal chart determines the plasma
magnetic field via $B_0=\partial_\theta X_0$
\cite[Definition~2.2(i),(iii) and (2.11)]{CEH25}, which is preserved by
the evolution.

\subsection{Analytical difficulties and highlights}

Constructing a finite-time splat singularity for two-dimensional ideal
MHD in finite-order Sobolev spaces poses four principal difficulties:
\begin{enumerate}
\item Because viscosity and surface tension are absent and the total
pressure vanishes identically on both lifts of the contact arc, the
Taylor sign condition $-\partial_n p\ge c>0$ is not available, and
forward evolution is in general ill-posed \cite{HL20}. We overcome this
by solving backward in time in material magnetic coordinates on a fixed
strip, without imposing any Taylor sign condition, while keeping the
magnetic field uniformly bounded away from zero and maintaining strong
$H^r$ ($r\ge4$) continuity in time.
\item Along the contact arc, two distinct boundary sheets coincide while
local parameterizations remain regular, so global Eulerian coordinates
degenerate at contact. Working on an immersed terminal annulus with two
disjoint lifted contact arcs and controlling the reversed flow on a fixed
strip yields linear gap closure at a uniform rate up to and including
both endpoints.
\item Unlike the constant-period conformal relation
$B_0=\partial_\theta X_0$ in \cite{CEH25}, a general divergence-free
nonvanishing magnetic field on an annulus has variable period
$\mathcal P(\psi)$ across flux circles. Normalizing the angle on each
level $\psi$ so that $B_0=\mu(\psi)\partial_\theta X_0$ with
$\mu(\psi)=2\pi/\mathcal P(\psi)$ preserves the skew-adjoint magnetic
derivative $\mu(\psi)\partial_\theta$ on every horizontal circle while
allowing nonconstant periods; the transverse derivative
$\partial_\psi\mu$ then enters the div--curl system and requires
variable-frequency transport estimates and a direct two-sided energy
estimate to obtain strong $C([0,T];H^r)$ continuity.
\item To compare the singular solution with nearby embedded solutions
obtained by opening the terminal gap while preserving the flux forms,
the fixed-strip existence time and stability bounds must remain
uniform as the initial gap vanishes. Decoupling the fixed-strip fixed
point from geometric separation yields a gap-independent existence
interval, $O(\eta_j)$ convergence in $H^{r-1}$, $O(\eta_j^\delta)$
convergence in $H^{r-\delta}$, $C^1$ stability of the first normal
intersection distances, and $H^{r+1}(S)$ stability of the terminal
pressure without inverse-gap loss.
\end{enumerate}

The main contributions of this work are thus twofold. First, it provides
a finite-time arc-contact (splat) singularity for two-dimensional
incompressible ideal MHD without surface tension or Taylor sign
condition, in Sobolev spaces $H^r$ ($r\ge4$), with linear closure up to
both endpoints and nonconstant magnetic periods. Second, it establishes
a complete quantitative perturbation theory for flux-preserving embedded
approximations on a uniform time interval up to the singular time.

\subsection{Terminal data and main theorem}
\label{S:terminal-data}

Fix an integer $r\ge4$. Let $S$ be a compact annulus equipped with a $C^{r+3}$ immersion $\iota:S\to\mathbb S^1\times\mathbb R$ of full rank up to the boundary, and endow $S$ with the pulled-back Euclidean metric and area, using physical coordinates separately on each sheet. The lower boundary maps once onto a smooth fixed graph, the remainder of $S$ lies above it, and the upper boundary winds once around the channel. There are two disjoint closed subarcs $I_+,I_-$ of the upper
boundary. Each maps diffeomorphically onto the same embedded regular
arc of positive length. Write $\mathcal M:I_+\to I_-$ for the resulting
matching of labels. The pairs $(a,\mathcal M(a))$ and their reversals,
$a\in I_+$, exhaust the coincidences of distinct points of $S$.
All fields at such a point are specified separately on its two lifts. The two adjacent fluid sheets lie on opposite sides. In local orthonormal coordinates $(x,y)$ with increasing $y$ directed from the minus sheet to the plus sheet, the two boundary graphs satisfy $f_+^0\ge f_-^0$, with the plus fluid above its graph and the minus fluid below its graph. These half-neighborhoods include extensions of both parameterized arcs past their endpoints, providing a common graph description through both endpoints of the contact arc.

Let $u_s,b_s$ be $H^r$ vector fields on $S$ that are divergence-free in physical coordinates and tangent to $\Gamma_w$, with $b_s$ tangent also to the upper boundary. Suppose
\begin{equation}
	|b_s|\ge c_0>0,\qquad (u_s^--u_s^+)\cdot N\ge a_0>0,
	\label{e:terminal-hyp}
\end{equation}
where $N$ is the unit normal from the minus sheet to the plus sheet on the closed contact arc, and $u_s^\pm$ denote the traces on its two lifts in $\partial S$. The velocity inequality holds through both endpoints.

\begin{theorem}[Finite-time arc contact]
	\label{T:main}
	For the terminal geometry and fields of Section~\ref{S:terminal-data}, there exist $T>0$ and a solution of \eqref{e:physical-mhd}--\eqref{e:physical-bc} on embedded fluid domains for $0\le t<T$. In material parameters, the free boundary converges in $H^{r+1/2}$ to the upper trace of $\iota\circ Z$ for an $H^r$ diffeomorphism $Z:\overline{\Sigma}\to S$ mapping horizontal circles onto the level curves of the magnetic flux function. Contact occurs along the prescribed closed arc. At each bank label on the closed arc, the first positive
	intersection along the current unit normal into the gap is on
	the opposite bank, allowing its local extension at an endpoint.
	Writing $w_\pm(\rho)$ for these distances at time $T-\rho$, we have uniformly on the closed arc
	\[
	 w_\pm(T-t)=(T-t)(u_s^--u_s^+)\cdot N+O((T-t)^2)
	 \ge a_0(T-t)/2 .
	\]

	The velocity and magnetic field are uniformly bounded in $H^r$ on the fluid domains, and $|b|\ge c_0/2$. Their material representatives converge to the prescribed terminal fields in $H^r$ on the fixed strip, with one-sided traces converging in $H^{r-1/2}$. The material total pressure converges in $H^r$. The limiting total pressure belongs to $H^{r+1}(S)$, its normal derivative belongs to $H^{r-1/2}$ on the lifted top circle, and its Dirichlet trace vanishes on both lifts.
\end{theorem}

\subsection{Organization of the paper}

Throughout the construction, $\rho$ denotes construction time,
increasing away from contact. Sections~\ref{S:frozen} and
\ref{S:fixed-point} use $t$ for the time variable of the strip problem;
in Section~\ref{S:contact}, we set $t=\rho$ and reserve $t=T-\rho$ for
physical time.

The remainder of the paper is organized as follows.
Section~\ref{S:frozen} solves the linear frozen-coefficient problem on
the reference strip via centered horizontal differences and a
divergence-form pressure equation retaining the magnetic flux, and
establishes strong $C([0,T];H^r)$ continuity via a two-sided energy
estimate on arbitrary time intervals. Section~\ref{S:fixed-point}
establishes transport estimates along variable-frequency magnetic
circles, proves stability one Sobolev order below the uniform $H^r$
bound, and corrects the integrated wall trace to obtain a unique fixed
point and Lipschitz stability in $H^{r-1}$. Section~\ref{S:contact}
constructs the initial magnetic chart from the terminal data, verifies
nonemptiness of the terminal data class (Proposition~\ref{P:example}),
shows that the reversed flow opens the gap across the entire contact arc
including both endpoints, identifies the limiting pressure in
$H^{r+1}(S)$, and proves Theorem~\ref{T:main}. Finally,
Section~\ref{S:approx} constructs and analyzes embedded approximations
with flux-preserving opened data, establishing a common existence
interval and quantitative stability estimates for the fields, charts,
first normal intersection distances, and terminal pressure.

\section{Spatial construction of the frozen solution}
\label{S:frozen}

On the reference strip $\Sigma=\mathbb S^1\times(-1,0)$ with coordinates $(\theta,\psi)$, lower edge $\Gamma_w=\{\psi=-1\}$, and upper edge $\Gamma_f=\{\psi=0\}$, we first solve a linear frozen-coefficient problem for the raw fields $(U,B)$.

\subsection{Data and the class of coefficients}

Spatial norms are taken on $\Sigma$ unless a boundary is indicated, and chart norms are measured using periodic displacements from a fixed lift. We abbreviate $C([0,T];H^m)$ and $L^\infty(0,T;H^m)$ by $C H^m$ and $L^\infty H^m$, respectively. Set $s=r-1$ and prescribe
\begin{equation}
	\begin{gathered}
		X_0\in H^r,\quad U_0,B_0\in H^r,\quad
		\mu\in H^r(-1,0),\quad\inf\mu>0,\\
		\mu\,\partial_\theta X_0=B_0,\quad J_0=\det\nabla X_0\ge c>0.
	\end{gathered}
	\label{e:data}
\end{equation}
The lower trace of $X_0$ parameterizes the smooth (at least $C^{r+3}$)
embedded fixed wall once with nonzero speed. We work with local lifts into the
plane; in particular, \eqref{e:data} requires only local invertibility
of $X_0$ rather than a global inverse on its image. We require $\operatorname{div}(P_0 U_0)=0$ in $\Sigma$ and $U_0\cdot B_0^\perp=0$ on $\Gamma_w$, where $P_0=\operatorname{adj}\nabla X_0$ and $z^\perp=(-z_2,z_1)$.

An input pair $(u,b)$ starts from $(U_0,B_0/\mu)$, belongs to $C([0,T];H^s)\cap L^\infty(0,T;H^r)$ with the sum of the two $L^\infty H^r$ norms bounded by $R$, and satisfies
\begin{equation}
	X=X_0+\int_0^t u,\qquad X_\theta=b,\qquad
	X|_{\Gamma_w}=\gamma(\sigma),
	\label{e:input}
\end{equation}
where $\gamma$ is the arclength parameterization of the wall and the lifts are chosen to agree initially. Here $b=X_\theta$ is the normalized chart tangent, $B$ is the physical magnetic field in material coordinates, and $\mu$ is time-independent. Let $e_\theta=(1,0)^T$ and $e_\psi=(0,1)^T$ be the coordinate basis vectors in $(\theta,\psi)$. For any vector field $W=(W_1,W_2)^T$ on $\Sigma$, we index its derivative matrix $\nabla W$ with physical components $i\in\{1,2\}$ as rows and strip coordinates $a\in\{\theta,\psi\}$ as columns, so $(\nabla W)_{ia}=\partial_a W_i$. Set
\[
\begin{gathered}
	F=\nabla X,\quad J=\det F,\quad M=F^{-1},\quad P=JM,\quad C=PM^T,\\
	n=P^T e_\psi=b^\perp,\qquad
	L\diamond\nabla W=\sum_{a\in\{\theta,\psi\}}\sum_{i=1}^2 L_{ai}\partial_a W_i=\operatorname{tr}(L\,\nabla W),
\end{gathered}
\]
where $L$ is any $2\times 2$ matrix with strip-coordinate rows $a\in\{\theta,\psi\}$ and physical-component columns $i\in\{1,2\}$ (such as $M$ and $P=\operatorname{adj}F$). By the Piola identity $\sum_a\partial_a P_{ai}=0$, we have $\operatorname{div}(PW)=P\diamond\nabla W$. For $TR$ sufficiently small depending only on the data, $F,P,M,C,J,J^{-1}$ are bounded in $H^{r-1}$ by a data-dependent constant $C_0$, since $\|F-F_0\|_{H^{r-1}}\le TR$. In particular, $J\ge c/2$, $C$ is uniformly elliptic, and $|b|$ has a positive lower bound. Their first time and first tangential derivatives are bounded in $L^\infty H^{r-1}$ by $C_R$, since $F_t=\nabla u$ and $F_\theta=\nabla b$. Throughout, $C_0$ denotes a data constant independent of $R$ that may increase from line to line, while $C_R$ may also depend on $R$.

On the wall $\Gamma_w$, write
\[
\tau=\gamma'(\sigma),\quad \nu=\tau^\perp,\quad
\lambda=\sigma_\theta,\quad v=\sigma_t,\quad
b=\lambda\tau,\quad u=v\tau,\quad n=\lambda\nu.
\]
The speed $|\lambda|$ stays positive and the degree is unchanged by $C^1$ closeness. The trace of $X_\theta=b$ gives $X|_{\Gamma_w}\in H^{r+1/2}$ locally in lifts. Smooth composition, with $\partial_\sigma\tau=\kappa\nu$, gives
\begin{equation}
	\|\nu,\tau\|_{H^{r+1/2}}+
	\|\lambda,v,\nu_t\|_{H^{r-1/2}}\le C_R,\qquad
	\nu_t=-\kappa v\tau.
	\label{e:wall-unit}
\end{equation}
Here and below, tuples inside a norm denote sums of norms.
For uniform estimates on a family we fix upper bounds for the
norms in \eqref{e:data} and lower bounds for $J_0$ and $\mu$.
In particular $|X_{0,\theta}|\ge c/\|\partial_\psi X_0\|_\infty$
by the determinant bound. The wall and a tubular neighborhood of
it are fixed. These constants control the wall lifts and the local
inverse matrices even when distinct upper labels have the same image.

\begin{lemma}[Extra tangential regularity of the frozen chart]
	\label{L:tangential-chart}
	Under \eqref{e:input}, the chart derivatives satisfy $F_\theta=\nabla b\in L^\infty(0,T;H^{r-1})$ and
	\[
	\partial_\theta^i(P,M,C,J,M^T)\in
	L^\infty(0,T;H^{r-i}),\qquad 1\le i\le r,
	\]
	with norms bounded by $C_R$ (where $H^0=L^2$), and the same bounds hold for smooth algebraic combinations of these matrices.
\end{lemma}
\begin{proof}
	Differentiating $F=\nabla X$ and using $X_\theta=b$
	gives $F_\theta=\nabla b$. With $A:B=\operatorname{tr}(A^T B)$ denoting the Frobenius inner product, the identities
	\[
	J_\theta=\operatorname{cof}F:F_\theta,\qquad
	M_\theta=-MF_\theta M,\qquad
	P_\theta=J_\theta M+JM_\theta,\qquad
	C_\theta=P_\theta M^T+P(M_\theta)^T
	\]
	and the algebra property of $H^{r-1}(\Sigma)$ prove
	the first tangential derivative bounds. Repeated
	tangential differentiation, the isotropic
	$H^{r-1}$ bounds on the undifferentiated coefficients,
	and the Sobolev product estimates yield
	$\partial_\theta^i(P,M,C,J)\in H^{r-i}$ for
	$1\le i\le r$. At $i=r$, this is an $L^2$ estimate.
\end{proof}

\subsection{Normal recovery and the pressure operator}

\begin{lemma}[Uniform div--curl recovery]
	\label{L:recover}
	Assume $r\ge4$ and $P\in H^{r-1}(\Sigma)$ has
	divergence-free columns.
	Suppose $n=P^Te_\psi$ satisfies $|n|\ge c_*>0$. Define
	$\mathcal DW=\operatorname{div}(PW)$ and
	$\mathcal RW=\operatorname{div}(PW^\perp)$. Then, for
	$0\le m\le r$,
	\begin{equation}
		\|W\|_{H^m}\le C_0\left(
		\sum_{a=0}^m\|\partial_\theta^aW\|_{L^2}
		+\|(\mathcal DW,\mathcal RW)\|_{H^{m-1}}
		\right),
		\label{e:recover}
	\end{equation}
	where the last term is omitted for $m=0$. The constant
	depends only on $c_*^{-1}$ and the $H^{r-1}$ bound for $P$.
\end{lemma}
\begin{proof}
	Let $W\in L^2$ have finite right-hand side in \eqref{e:recover}.
	The coefficients of $\partial_\psi W$ in the two
	div--curl expressions form the matrix
	\[
	Q(n)=
	\begin{pmatrix}n_1&n_2\\ n_2&-n_1\end{pmatrix},
	\qquad \det Q(n)=-|n|^2.
	\]
	Indeed, the normal part of $\mathcal DW$ is
	$n\cdot\partial_\psi W$, while that of $\mathcal RW$
	is $-n^\perp\cdot\partial_\psi W$. All remaining
	terms contain only $\partial_\theta W$. Since $|n|$
	is bounded below, $Q(n)^{-1}$ is a smooth rational
	function of $n$ with denominator $|n|^2$. The Sobolev
	composition theorem gives controlled coefficients
	$A_0,A_1\in H^{r-1}$ such that
	\begin{equation}
		\partial_\psi W
		=A_0(\mathcal DW,\mathcal RW)
		+A_1\partial_\theta W.
		\label{e:recover-firstorder}
	\end{equation}
	For $m\ge1$ this identity first holds in distributions.
	Indeed, $P$ and $Q(n)^{-1}$ belong to $W^{1,\infty}$, so they
	multiply $H^{-1}$, and the columns of $P$ are divergence-free.
	The right-hand side is in $L^2$ at $m=1$, giving $W\in H^1$.
	For higher orders argue first by total order and then by the
	number of normal derivatives.
Let $\alpha=(\alpha_\psi,\alpha_\theta)$ with $\alpha_\psi+\alpha_\theta\le m-1$ and apply
$\partial_\psi^{\alpha_\psi}\partial_\theta^{\alpha_\theta}$ to
\eqref{e:recover-firstorder}. The terms with no derivative
on $A_0,A_1$ contain either
$\partial^\alpha(\mathcal DW,\mathcal RW)$ or
$\partial_\psi^{\alpha_\psi}\partial_\theta^{\alpha_\theta+1}W$.
The latter has one fewer normal derivative than the
derivative $\partial_\psi^{\alpha_\psi+1}\partial_\theta^{\alpha_\theta}W$
being recovered, and is therefore handled by induction
on the number of normal derivatives at fixed total order.

For a term with $i\ge1$ derivatives on a coefficient,
write $\beta\le\alpha$, $|\beta|=i$. Its coefficient
factor is a derivative of $A_j\in H^{r-1}$ and hence
belongs to $H^{r-1-i}$. The remaining field factor has
at most $m-i$ derivatives of $W$ (the extra
$\partial_\theta$ in the $A_1$ term is included).
At the top level $m=r$, the induction has already
controlled $W$ in $H^{r-1}$ before the last normal
derivative is recovered. Thus the field factor has
regularity at least $H^{i-1}$ at the critical
allocation. The two indices add to $r-2>1$, which in
two dimensions gives the product in $L^2$; at the
borderline allocation $(H^1,H^1)$ one may use
$H^1\hookrightarrow L^4$ for both factors. If one
factor has more than one derivative of Sobolev surplus,
use its $L^\infty$ embedding and the other factor in
$L^2$. The same allocation applies to the $A_0$ terms
with the scalar data. This proves the induction step
without requiring a derivative of $A_0$ or $A_1$ beyond
order $r-1$. Starting with $m=0$ and proceeding in
increasing total order gives \eqref{e:recover}.
At each step the product rule holds distributionally by local
smoothing of the factors. In the leading term one may pass to the
limit in $H^{-1}$ using convergence of the coefficients in
$W^{1,\infty}$. The preceding bounds then identify every term
as an $L^2$ function.
\end{proof}

Let $L=\partial_\theta$ or $L=L_h=(S_h-S_{-h})/(2h)$, where $(S_h f)(\theta,\psi)=f(\theta+h,\psi)$ translates by $h$ in $\theta$ ($0<h<1$), and write $L_\mu=\mu L$. Multiplication by $\mu$ commutes with the horizontal operators. For trial fields $(U,B)$, set
\begin{equation}
	f=P_t\diamond\nabla U,\qquad K=P L_\mu B,\qquad
	g=\lambda U\cdot\nu_t.
	\label{e:weakdata}
\end{equation}
Let $q$ have zero top trace and solve, for every $H^1$ test function $\phi$ with zero top trace,
\begin{equation}
	\int_\Sigma C\nabla q\cdot\nabla\phi
	=\int_\Sigma K\cdot\nabla\phi-\int_\Sigma f\phi
	-\langle g,\phi|_{\Gamma_w}\rangle.
	\label{e:weak}
\end{equation}
Here the minus sign accounts for the outward normal $-e_\psi$. Thus $W=M^T\nabla q$ satisfies $\mathcal D W=f+\operatorname{div}K$, $\mathcal R W=0$ (since $JM z^\perp=(F^T z)^\perp$ gives $PW^\perp=(\nabla q)^\perp$ distributionally), and $(PW-K)\cdot e_\psi=g$ on $\Gamma_w$.

\begin{lemma}[Pressure bounds]
	\label{L:pressure}
	For general data $K\in H^{r-1}$, $f\in H^{r-2}$, and $g\in H^{r-3/2}(\Gamma_w)$ in
	\eqref{e:weak}, the solution $q$ and $W=M^T\nabla q$ satisfy
	\[
	 \|q\|_{H^r}+\|W\|_{H^{r-1}}
	 \le C_0\bigl(\|K\|_{H^{r-1}}+\|f\|_{H^{r-2}}
                     +\|g\|_{H^{r-3/2}(\Gamma_w)}\bigr).
	\]
	For the data \eqref{e:weakdata}, write $H=\|U,B\|_{H^r}$.
	For either choice of $L$,
	\begin{equation}
		\|q\|_{H^r}+\|W\|_{H^{r-1}}\le C_R H.
		\label{e:pressure-bound}
	\end{equation}
	For fixed $h>0$ and $L=L_h$, one also has
	\[\|W\|_{H^r}+\|\partial_\theta^r q\|_{H^1}\le C_{R,h}H.\]
\end{lemma}
\begin{proof}
	The zero top trace and Poincar\'e's inequality give
	coercivity of \eqref{e:weak}, hence a unique weak solution.
	Before differentiating tangentially, test \eqref{e:weak}
	with $\phi=q$. Uniform ellipticity, Poincar\'e's
	inequality, and the trace theorem yield
	\[
	 \|q\|_{H^1}
	 \le C_R\bigl(
	   \|K\|_{L^2}+\|f\|_{L^2}
	   +\|g\|_{H^{-1/2}(\Gamma_w)}
	 \bigr)
	 \le C_R H.
	\]
	The last inequality uses \eqref{e:weakdata}. For general data
	we keep the preceding data norm. This starts the induction and controls $\|W\|_{L^2}\le C_RH$ in the $m=1$
	tangential estimate below. At each subsequent level,
	the already established lower-order pressure estimate
	controls the term $\|W\|_{H^{m-1}}$.
	The tangential elliptic estimate used in the bootstrap is
	\begin{equation}
		\|\nabla\partial_\theta^m q\|_{L^2}
		\le C_R\left(
		\|W\|_{H^{m-1}}+
		\|\partial_\theta^mK\|_{L^2}
		+\|f\|_{H^{m-1}}+
		\|g\|_{H^{m-1/2}(\Gamma_w)}
		\right).
		\label{e:pressure-tangential}
	\end{equation}
	To derive it, differentiate the weak equation tangentially
	$m$ times in the distributional sense. The leading term
	is coercive. The coefficient commutator is
	\[
		[\partial_\theta^m,C]\nabla q
		=\sum_{i=1}^m c_{m,i}
		(\partial_\theta^iC)
		\nabla\partial_\theta^{m-i}q.
	\]
	For $m\le r-1$, the two factors have regularities
	$H^{r-1-i}$ and $H^{i-1}$. Their indices sum to
	$r-2>1$. The endpoint cases are estimated by placing
	the factor with positive Sobolev surplus in $L^\infty$.
	At the fixed-step top level $m=r$, the terms with
	$i\le r-1$ are treated in the same way, while the
	$i=r$ term is estimated using the additional tangential
	bound $\partial_\theta^r C\in L^2$ and
	$\nabla q\in H^{r-1}\hookrightarrow L^\infty$.
	Thus the commutator is bounded in $L^2$ by
	$C_R\|W\|_{H^{m-1}}$ for $m\le r-1$, and by
	$C_{R,h}H$ at the fixed-step top level. For the volume source, integrating by parts once in $\theta$ gives
	\[
	 -\int_\Sigma (\partial_\theta^m f)\,\phi
	 =\int_\Sigma (\partial_\theta^{m-1} f)\,\partial_\theta\phi,
	\]
	so $\|f\|_{H^{m-1}}$ controls its pairing with $\|\nabla\phi\|_{L^2}$. On $\Gamma_w$, the boundary term $\langle\partial_\theta^m g,\phi|_{\Gamma_w}\rangle$ pairs $H^{-1/2}(\Gamma_w)$ with $H^{1/2}(\Gamma_w)$, so $\|g\|_{H^{m-1/2}(\Gamma_w)}$ suffices by the trace theorem.

	To justify these tangential differentiations rigorously, let $\Delta_\ell=(S_\ell-I)/\ell$ for $\ell\ne0$ and test the $(m-1)$-times differentiated weak equation with $\Delta_{-\ell}\phi$ (where $\phi\in H^1(\Sigma)$ vanishes on $\Gamma_f$). Using the discrete integration-by-parts identity $\int_\Sigma u\,\Delta_{-\ell} v=-\int_\Sigma (\Delta_\ell u)\,v$ and the product rule $\Delta_\ell(AB)=(S_\ell A)\Delta_\ell B+(\Delta_\ell A)B$ yields
	\begin{align*}
	 \int_\Sigma (S_\ell C)\nabla(\Delta_\ell\partial_\theta^{m-1} q)\cdot\nabla\phi
	 &=-\int_\Sigma (\Delta_\ell C)\nabla\partial_\theta^{m-1} q\cdot\nabla\phi
	   -\int_\Sigma \Delta_\ell\bigl([\partial_\theta^{m-1},C]\nabla q\bigr)\cdot\nabla\phi\\
	 &\quad+\int_\Sigma (\Delta_\ell\partial_\theta^{m-1} K)\cdot\nabla\phi
	   +\int_\Sigma (\partial_\theta^{m-1} f)\,\Delta_{-\ell}\phi
	   -\langle\Delta_\ell\partial_\theta^{m-1} g,\phi|_{\Gamma_w}\rangle.
	\end{align*}
	Setting $\phi=\Delta_\ell\partial_\theta^{m-1} q$, the translated matrix $S_\ell C$ remains uniformly elliptic with the same constant, the difference quotients of the coefficients and data are bounded uniformly in $\ell$ by their next tangential derivatives, and $\|\Delta_{-\ell}\phi\|_{L^2}\le\|\partial_\theta\phi\|_{L^2}$. Passing to a weak limit as $\ell\to0$ gives $\nabla\partial_\theta^m q\in L^2$ and \eqref{e:pressure-tangential}.

	To close one step of the induction, first use
	$\nabla q=F^TW$ to control $\|\nabla q\|_{H^{m-1}}$ by
	$C_0\|W\|_{H^{m-1}}$ for $1\le m\le r$. Next write
	\[
	 \partial_\theta^mW=M^T\nabla\partial_\theta^m q
	    +[\partial_\theta^m,M^T]\nabla q .
	\]
	The first term is bounded by \eqref{e:pressure-tangential}.
	The same product estimates as for $C$ apply to $M^T$,
	including the $L^4\cdot L^4$ estimate when both factors
	are in $H^1$. This supplies the pure tangential derivative
	needed in \eqref{e:recover}. Since
	$\mathcal DW=f+\operatorname{div}K$ and $\mathcal RW=0$,
	we recover $W$ in $H^m$ once
	$\operatorname{div}K\in H^{m-1}$. In particular the last
	step uses only $\partial_\theta^rK\in L^2$ and
	$\operatorname{div}K\in H^{r-1}$.

	For general data, $K\in H^{r-1}$ controls
	$\partial_\theta^m K$ in $L^2$ and $\operatorname{div} K$
	in $H^{m-1}$ for $1\le m\le r-1$. In this range the
	commutators use only the isotropic $H^{r-1}$ coefficient bounds.
	Iterating \eqref{e:pressure-tangential} and \eqref{e:recover}
	and using $\nabla q=F^T W$ and the zero upper trace proves
	the first estimate of the lemma.

	For the data \eqref{e:weakdata} and $1\le m\le r-1$, uniformly for
	$L=\partial_\theta$ and $L=L_h$, we have
	\[
		\|\partial_\theta^mK\|_{L^2}+
		\|\operatorname{div}K\|_{H^{m-1}}
		+\|f\|_{H^{m-1}}
		+\|g\|_{H^{m-1/2}(\Gamma_w)}
		\le C_RH.
	\]
	Here $LB$ is uniformly bounded in $H^{r-1}$;
	$\mu\in H^r(-1,0)$; and the tangential derivatives of
	$P$ have the required bounds because $X_\theta=b$
	and $b\in H^r$. Also $f=P_t\diamond\nabla U$ is
	controlled by $P_t,\nabla U\in H^{r-1}$, while
	$g=\lambda U\cdot\nu_t$ is controlled by
	\eqref{e:wall-unit} and the one-dimensional algebra
	property of $H^{r-1/2}(\Gamma_w)$. The general estimate therefore
	gives \eqref{e:pressure-bound}.

	At $m=r$, the argument is used only for a fixed
	$h>0$ with $L=L_h$. The needed bounds are
	\[
		\|\partial_\theta^rK\|_{L^2}+
		\|\operatorname{div}K\|_{H^{r-1}}
		\le C_{R,h}H.
	\]
	For $\partial_\theta^rK$, expand
	$\partial_\theta^r(P\mu L_hB)$ by Leibniz's rule.
	If no derivative falls on $P$, use
	$P\in H^{r-1}\hookrightarrow L^\infty$ and
	$L_hB\in H^r$ for fixed $h$. If at least one derivative
	falls on $P$, use
	$\partial_\theta^iP\in H^{r-i}$ for $1\le i\le r$,
	which follows from $X_\theta=b\in H^r$. The resulting
	products lie in $L^2$, with constants allowed to depend
	on $h$. For the divergence, Piola's identity gives
	\[
		\operatorname{div}K
		=P\diamond\nabla(\mu L_hB)\in H^{r-1}.
	\]
	The $f$ and $g$ bounds are unchanged. This proves
	\[
		\|W\|_{H^r}
		+\|\partial_\theta^rq\|_{H^1}
		\le C_{R,h}H. \qedhere
	\]
\end{proof}

\subsection{Uniform energy and the limit of centered differences}

\begin{theorem}[Frozen spatial solver]
	\label{T:frozen}
	For every input \eqref{e:input}, there is a unique raw solution of
	\begin{equation}
		U_t=\mu\partial_\theta B-M^T\nabla q,\qquad B_t=\mu\partial_\theta U,
		\qquad \mathcal D U=0,\quad U\cdot\nu|_{\Gamma_w}=0
		\label{e:raw}
	\end{equation}
	with data \eqref{e:data} and pressure \eqref{e:weak} for $L=\partial_\theta$. It satisfies
	\begin{align}
		\sup_t\|U,B\|_{H^r}&\le C_0\exp(C_R T),\label{e:radius}\\
		\|U_t,B_t\|_{L^\infty H^{r-1}}+\|q\|_{L^\infty H^r}
		&\le C_R\exp(C_R T).
		\label{e:timelow}
	\end{align}
	For the representative determined by \eqref{e:weak} at each time,
	$U,B,q\in C([0,T];H^r)$ and $U,B\in C^1([0,T];H^{r-1})$.
\end{theorem}
\begin{proof}
	Replace $\partial_\theta$ in both principal terms of \eqref{e:raw} by $L_h$ and take $L=L_h$ in \eqref{e:weakdata}. By Lemma~\ref{L:pressure}, this defines a bounded linear evolution on $H^r\times H^r$ at fixed $h$. For fixed trial fields the Galerkin solutions of \eqref{e:weak} in a nested sequence of finite-dimensional test spaces with dense union are measurable in time. Coercivity gives convergence in $H^1$, hence strong measurability of $W$ in $L^2$. Testing its spatial derivatives against smooth compactly supported functions and using the fixed-$h$ bound gives weak measurability in $H^r$ by density. Separability gives strong measurability there. Picard iteration of the integral equation converges on $[0,T]$, yielding absolutely continuous $H^r$ fields (suppressing $h$ in the notation). Differentiating the constraints in time and substituting $U_t=\mu L_h B-W$, $K=P\mu L_h B$, $\mathcal D W=f+\operatorname{div}K$, and $(PW-K)\cdot e_\psi=g$ on $\Gamma_w$ (together with $n=\lambda\nu=P^T e_\psi$) gives
	\begin{align*}
	\partial_t(\mathcal D U)&=\operatorname{div}(P U_t)+P_t\diamond\nabla U
	 =\operatorname{div}K-\mathcal D W+f=0,\\
	\lambda\,\partial_t(U\cdot\nu)&=n\cdot U_t+\lambda U\cdot\nu_t
	 =(K-PW)\cdot e_\psi+g=0 \qquad\text{on }\Gamma_w.
	\end{align*}
	Since $\mathcal D U(0)=0$ and $(U\cdot\nu)(0)|_{\Gamma_w}=0$, both constraints hold for all $t\in[0,T]$, and $g=\lambda U\cdot\nu_t=U\cdot n_t$ along the evolution (as $n_t=\lambda_t\nu+\lambda\nu_t$ and $U\cdot\nu=0$).

	Consider the energy $E_h=E_h^{\mathrm{tan}}+\mathcal C_h$, where
	\begin{equation}
		E_h^{\mathrm{tan}}=\frac12\sum_{a=0}^r\int_\Sigma J
		(|\partial_\theta^a U|^2+|\partial_\theta^a B|^2),\qquad
		\mathcal C_h=\|(\mathcal R U,\mathcal R B,\mathcal D B)\|_{H^{r-1}}^2.
		\label{e:energy}
	\end{equation}
	Here $H=\|U\|_{H^r}+\|B\|_{H^r}$, and the squared constraint
	norm in \eqref{e:energy} denotes the sum of the three squares,
	each computed by summing squared $L^2$ norms of all derivatives
	of order at most $r-1$.
	By \eqref{e:recover}, $H^2\le C_0 E_h$ and $E_h(0)\le C_0$. From the translation identity
	\[
	[L_h,A]z=\frac{(S_h A-A)S_h z-(S_{-h} A-A)S_{-h}z}{2h},
	\]
	integrating $A_\theta$ along the two shifts gives
	\[
	 [L_h,A]z=\frac12\int_0^1
	 \big((S_{\xi h}A_\theta)S_hz+(S_{-\xi h}A_\theta)S_{-h}z\big)\,d\xi .
	\]
	Hence $\|[L_h,A]z\|_{H^{r-1}}\le C\|A_\theta\|_{H^{r-1}}\|z\|_{H^{r-1}}$ and $\|[L_h,A]z\|_{L^2}\le \|A_\theta\|_\infty\|z\|_{L^2}$. Since $L_h$ is skew-adjoint in $\theta$ and $\mu=\mu(\psi)$ is independent of $\theta$, for $D=\partial_\theta^a$ ($0\le a\le r$) we have
	\begin{align*}
	 \int_\Sigma J\bigl(DU\cdot\mu L_h DB+DB\cdot\mu L_h DU\bigr)
	 &=\int_\Sigma \mu\bigl(J\,L_h(DU)-L_h(J\,DU)\bigr)\cdot DB\\
	 &=-\int_\Sigma \mu[L_h,J](DU)\cdot DB,
	\end{align*}
	which is bounded by $C_R H^2$, as is the contribution of $J_t$. For any vector field $V$, expanding $\operatorname{div}(P(\mu L_h V))=\mu\operatorname{div}(P L_h V)+\mu_\psi (P L_h V)\cdot e_\psi$ and using the Piola identity $\operatorname{div}(P L_h V)=P\diamond\nabla(L_h V)=L_h(P\diamond\nabla V)-[L_h,P]\diamond\nabla V$ together with $(P L_h V)\cdot e_\psi=n\cdot L_h V$ yields
	\begin{equation}
		\mathcal D(\mu L_h V)=\mu L_h\mathcal D V
		-\mu[L_h,P]\diamond\nabla V+\mu_\psi n\cdot L_h V.
		\label{e:comm}
	\end{equation}
	We now write out the constraint evolution, including the
	time dependence of $P$. For every sufficiently regular
	field $W$,
	\[
	\partial_t(\mathcal DW)=\mathcal D(W_t)
	 +P_t\diamond\nabla W,\qquad
	\partial_t(\mathcal RW)=\mathcal R(W_t)
	 +P_t\diamond\nabla W^\perp.
	\]
	The Piola identity and the two-dimensional identity
	\[
	P(M^T\nabla q)^\perp=(\nabla q)^\perp
	\]
	show that the pressure makes no contribution to
	$\partial_t\mathcal RU$, since
	$\operatorname{div}(\nabla q)^\perp=0$.
	Using \eqref{e:comm} gives the exact system
	\begin{align}
	(\mathcal RU)_t&=\mu L_h\mathcal RB+F_U,
	\label{e:constraint-RU}\\
	(\mathcal RB)_t&=\mu L_h\mathcal RU+F_B,
	\label{e:constraint-RB}\\
	(\mathcal DB)_t&=F_D,
	\label{e:constraint-DB}
	\end{align}
	where
	\begin{align*}
	F_U={}&-\mu[L_h,P]\diamond\nabla B^\perp
	 +\mu_\psi n\cdot L_hB^\perp
	 +P_t\diamond\nabla U^\perp,\\
	F_B={}&-\mu[L_h,P]\diamond\nabla U^\perp
	 +\mu_\psi n\cdot L_hU^\perp
	 +P_t\diamond\nabla B^\perp,\\
	F_D={}&-\mu[L_h,P]\diamond\nabla U
	 +\mu_\psi n\cdot L_hU
	 +P_t\diamond\nabla B.
	\end{align*}
	Here the term $\mu L_h\mathcal DU$ in the last
	equation vanishes because the velocity constraint
	$\mathcal DU=0$ is propagated by the pressure equation.
	By Lemma~\ref{L:tangential-chart}, the commutator
	estimate and the algebra property of $H^{r-1}$,
	\[
	\|F_U\|_{H^{r-1}}+
	\|F_B\|_{H^{r-1}}+
	\|F_D\|_{H^{r-1}}
	\le C_R\bigl(\|U\|_{H^r}+\|B\|_{H^r}\bigr).
	\]
	Applying $\partial^\alpha$ with
	$|\alpha|\le r-1$ to \eqref{e:constraint-RU}--\eqref{e:constraint-RB}
	and noting that $\mu=\mu(\psi)$, the only commutators are
	\[
	[\partial^\alpha,\mu L_h]Z
	=\sum_{j=1}^{\alpha_\psi}
	\binom{\alpha_\psi}{j}
	(\partial_\psi^j\mu)
	L_h\partial_\psi^{\alpha_\psi-j}
	\partial_\theta^{\alpha_\theta}Z.
	\]
	Every field factor on the right has total derivative
	order at most $|\alpha|$; hence it is controlled by
	$\|Z\|_{H^{r-1}}$. The one-dimensional Sobolev
	bounds for $\mu\in H^r(-1,0)$ control the coefficient
	factors. The principal terms cancel exactly in the
	paired $L^2$ energy because $L_h$ is skew-adjoint in
	$\theta$ and $\mu$ is independent of $\theta$:
	\[
	\langle \partial^\alpha\mathcal RU,
	 \mu L_h\partial^\alpha\mathcal RB\rangle
	+\langle \partial^\alpha\mathcal RB,
	 \mu L_h\partial^\alpha\mathcal RU\rangle=0.
	\]
	Consequently,
	\[
	\left|\frac{d}{dt}\mathcal C_h\right|
	\le C_R\mathcal C_h
	 +C_R\bigl(\|U\|_{H^r}^2+\|B\|_{H^r}^2\bigr).
	\]
	It remains to estimate the pressure in the tangential energy.
	For $D=\partial_\theta^a$ ($0\le a\le r$), the
pressure commutator is
\[
 [D,M^T]\nabla q
 =\sum_{i=1}^a\binom ai
   (\partial_\theta^iM^T)
   \nabla\partial_\theta^{a-i}q.
\]
Lemma~\ref{L:tangential-chart} gives
$\partial_\theta^iM\in H^{r-i}$. For $a=r$,
the terms with $i<r$ are controlled by the
two-dimensional product estimates; the endpoint
$i=r$ is controlled by
$\partial_\theta^rM\in L^2$ and
$\nabla q\in H^{r-1}\hookrightarrow L^\infty$.
Thus
\[
 \|[D,M^T]\nabla q\|_{L^2}\le C_RH
\]
uniformly for $0\le a\le r$. Integrating by parts gives
	\begin{equation}
		-\int J DU\cdot M^T\nabla Dq
		=\int Dq\,\mathcal D(DU)+
		\langle Dq|_{\Gamma_w},n\cdot DU\rangle.
		\label{e:parts}
	\end{equation}
Here $\mathcal D(DU)=-[D,P]\diamond\nabla U$ is bounded in
$L^2$ by $C_R H$ by the same product estimates. The wall sign
in \eqref{e:parts} corresponds to the inward flux of $PDU$.
For $a<r$ we can take traces directly. Differentiating
$\nu\cdot U=0$ on the wall gives
\begin{equation}
 n\cdot DU=-\lambda[D,\nu]\cdot U
 =-\lambda\sum_{i=1}^a\binom ai
 (\partial_\theta^i\nu)\cdot\partial_\theta^{a-i}U .
 \label{e:wall-normal-commutator}
\end{equation}
This formula keeps $\lambda$ outside the differentiation. By
\eqref{e:wall-unit} each term is bounded in $H^{1/2}(\Gamma_w)$
by $C_R H$, even for $a=r$ on the right-hand side.

To identify the flux at $a=r$, keep the evolution step $h$ fixed.
Set $\Delta_\ell=(S_\ell-I)/\ell$ and
$D_\ell=\Delta_\ell\partial_\theta^{r-1}$. Then $D_\ell U\in H^1$
for each $\ell\ne0$, and its wall trace satisfies
\begin{equation}
\begin{aligned}
 n\cdot D_\ell U&=-\lambda[D_\ell,\nu]\cdot U,\\
 [D_\ell,\nu]\cdot U
 &=(\Delta_\ell\nu)\cdot S_\ell\partial_\theta^{r-1}U
   +\Delta_\ell\bigl([\partial_\theta^{r-1},\nu]\cdot U\bigr).
\end{aligned}
\label{e:top-wall-commutator}
\end{equation}
The first product converges in $H^{1/2}$ since its factors converge
in $H^{r-1/2}$ and $H^{1/2}$. Inside the last quotient the factors
belong to $H^{r+1/2-i}$ and $H^{i+1/2}$ for $1\le i\le r-1$.
Both indices are at least $3/2$, so this quotient also converges
in $H^{1/2}$. Multiplication by $\lambda$ preserves this convergence.

In the strip, $PD_\ell U\to PDU$ in $L^2$, and
\[
 \operatorname{div}(PD_\ell U)=-[D_\ell,P]\diamond\nabla U
 \longrightarrow -[D,P]\diamond\nabla U\quad\text{in }L^2 .
\]
The analog of the first product in
\eqref{e:top-wall-commutator} uses $\Delta_\ell P\to P_\theta$
in $H^{r-1}$ and a translated $L^2$ derivative of $U$. Inside the
quotient the factors now have orders $H^{r-i}$ and $H^i$, whose
product lies in $H^1$ for $1\le i\le r-1$ and $r\ge4$.
Continuity of the normal trace from $H(\operatorname{div};\Sigma)$
to $H^{-1/2}(\partial\Sigma)$ therefore identifies the strong
$H^{1/2}$ limit on the wall with the inward trace of $PDU$.
This proves \eqref{e:wall-normal-commutator} at the top order in
the sense needed for Green's formula.

For fixed $h$, Lemma~\ref{L:pressure} gives $Dq\in H^1$, justifying
\eqref{e:parts}. Its trace equals $D$ applied to the trace of $q$
by tangential translation, and hence vanishes on $\Gamma_f$.
For the bound independent of $h$, use only
\[
 \|(Dq)|_{\Gamma_w}\|_{H^{-1/2}}
 \le C\|q|_{\Gamma_w}\|_{H^{r-1/2}}
 \le C_R H .
\]
Thus the dual pairing in \eqref{e:parts} is bounded by $C_R H^2$.
Combining the estimates, the tangential field energy
$E_h^{\mathrm{tan}}$ satisfies
\[
\left|\frac{d}{dt}E_h^{\mathrm{tan}}\right|
\le C_R\bigl(\|U\|_{H^r}^2+\|B\|_{H^r}^2\bigr),
\]
where the principal magnetic terms contribute only
$\mu[L_h,J]$ and $J_t$, and the pressure contribution
is bounded by the bulk commutator, the divergence
commutator, and the dual boundary pairing established
above.
Since $J$ is uniformly positive and bounded, and the
uniform div--curl recovery estimate implies
\[
\|U\|_{H^r}^2+\|B\|_{H^r}^2
\le C_0\left(E_h^{\mathrm{tan}}+\mathcal C_h\right)
\le C_0E_h,
\]
we obtain the closed differential inequality
\[
\left|\frac{d}{dt}E_h\right|\le C_RE_h,
\qquad E_h(0)\le C_0,
\]
with $C_R$ independent of $h$. Gronwall's inequality
proves \eqref{e:radius}; \eqref{e:timelow} follows
from \eqref{e:pressure-bound}.

Let $h_n\downarrow0$ be any sequence.
The uniform estimate \eqref{e:radius}, together with
\eqref{e:timelow}, gives
\[
 \sup_n\bigl(\|U_{h_n},B_{h_n}\|_{L^\infty H^r}
 +\|\partial_tU_{h_n},\partial_tB_{h_n}\|_{L^\infty H^{r-1}}\bigr)
 <\infty.
\]
The compact embedding $H^r(\Sigma)\Subset H^{r-1}(\Sigma)$
and the time equicontinuity imply, after extraction,
\[
 (U_{h_n},B_{h_n})\longrightarrow(U,B)
 \quad\text{strongly in }C([0,T];H^{r-1}),
 \quad
 (U_{h_n},B_{h_n})\overset{*}{\rightharpoonup}(U,B)
 \quad\text{in }L^\infty(0,T;H^r).
\]
By the pressure bound, after a further extraction,
$q_{h_n}\overset{*}{\rightharpoonup}q$ in
$L^\infty(0,T;H^r)$. The bounded trace map preserves
this weak-star convergence, so $q|_{\Gamma_f}=0$ almost everywhere
in time.

Write $h=h_n$ on the extracted subsequence. For $V_h\in\{U_h,B_h\}$
with limit $V$, the translation formula gives
\begin{equation}
\begin{aligned}
 L_h V_h&=\tfrac12\int_{-1}^1 S_{\xi h}\partial_\theta V_h\,d\xi,\\
 \|L_hV_h-\partial_\theta V\|_{C H^{r-2}}
 &\le \tfrac h2\|V_h\|_{L^\infty H^r}
       +\|V_h-V\|_{C H^{r-1}}\longrightarrow0 .
\end{aligned}
\label{e:shift-limit}
\end{equation}
Indeed, $\|(S_y-I)z\|_{H^{r-2}}\le |y|\|z\|_{H^{r-1}}$.
The coefficients are fixed throughout this limit. Consequently
$K_h\to K$ and $f_h\to f$ in $L^\infty H^{r-2}$, and
$g_h\to g$ in $L^\infty H^{r-3/2}(\Gamma_w)$ by the trace theorem,
with data \eqref{e:weakdata} evaluated at $(U,B)$ and $L=\partial_\theta$.

Let $q_*$ solve \eqref{e:weak} with these limiting data. Testing the
difference of the two variational equations by $q_h-q_*$ gives
at almost every time
\begin{equation}
 \|q_h-q_*\|_{H^1}\le C_0\bigl(
 \|K_h-K\|_{L^2}+\|f_h-f\|_{L^2}+
 \|g_h-g\|_{H^{-1/2}(\Gamma_w)}\bigr).
 \label{e:coercive-limit}
\end{equation}
The right-hand side tends to zero in $L^\infty(0,T)$.
Thus $q_*=q$ by the weak-star limit, and interpolation with
\eqref{e:pressure-bound} yields $q_h\to q$ in $L^\infty H^{r-1}$.
In particular $M^T\nabla q_h$ and both evolution right-hand sides
converge strongly in $L^\infty H^{r-2}$. Passing to the integral
equations gives \eqref{e:raw} with the prescribed initial data.
The divergence and wall constraints follow from $C H^{r-1}$
convergence. At each time the uniform $H^r$ bound and strong
$H^{r-1}$ convergence give weak $H^r$ convergence, hence
\eqref{e:radius} by lower semicontinuity. The same argument along
sequences of times gives weak $H^r$ continuity. The limiting
equations and Lemma~\ref{L:pressure} give \eqref{e:timelow}.

For uniqueness, let $(\delta U,\delta B,\delta q)$
be the difference of two solutions with the same frozen
input and the same initial data. Then
\[
 \delta U_t=\mu\partial_\theta\delta B-M^T\nabla\delta q,
 \qquad
 \delta B_t=\mu\partial_\theta\delta U,
 \qquad
 \mathcal D\delta U=0,\quad
 \delta U\cdot\nu|_{\Gamma_w}=0.
\]
Set
\[
 \mathcal E(t)=\frac12\int_\Sigma
 J\bigl(|\delta U|^2+|\delta B|^2\bigr).
\]
The pressure contribution is
\[
 -\int_\Sigma J\delta U\cdot M^T\nabla\delta q
 =-\int_\Sigma P\delta U\cdot\nabla\delta q=0,
\]
by integration by parts, $\operatorname{div}(P\delta U)=0$,
the homogeneous wall condition
$(P\delta U)\cdot e_\psi=n\cdot\delta U=0$,
and $\delta q|_{\Gamma_f}=0$. The two magnetic principal
terms combine to
\[
 \int_\Sigma \mu J\,\partial_\theta
       (\delta U\cdot\delta B)
 =-\int_\Sigma \mu J_\theta
       \delta U\cdot\delta B,
\]
which is bounded by $C_R\mathcal E$; the derivative
of the weight contributes at most
$C_R\mathcal E$ as well. Hence
$|\mathcal E'(t)|\le C_R\mathcal E(t)$ and
$\mathcal E(0)=0$, so $\delta U=\delta B=0$.
The same absolute derivative bound gives uniqueness from any time
$t_0$ in both directions for solutions on the same coefficient path.
The difference pressure then solves the homogeneous
coercive problem \eqref{e:weak} with zero top trace,
and therefore $\delta q=0$.
Uniqueness also gives convergence of the full family in
$C H^{r-1}$ for the fields and in $L^\infty H^{r-1}$ for the
pressures, since every sequence has a subsequence with these limits.

\emph{Energy on an arbitrary time interval.}
Let $E$ be \eqref{e:energy} on the limiting fields and write
$H(t)=\|U(t),B(t)\|_{H^r}$. At this stage we have weak $H^r$
continuity, $U,B\in W^{1,\infty}(0,T;H^{r-1})$ and
$q\in L^\infty H^r$. The velocity constraints hold at every time
by $H^{r-1}$ continuity. Thus $H(t)^2\le C_0 E(t)$ everywhere,
and $E$ is bounded and measurable. We prove directly that
\begin{equation}
\begin{aligned}
 |E(t)-E(t_0)|&\le C_R\int_{t_0}^t E(z)\,dz
                         &&(0\le t_0\le t\le T),\\
 e^{-C_R|t-t_0|}E(t_0)&\le E(t)\le e^{C_R|t-t_0|}E(t_0)
                         &&(t,t_0\in[0,T]).
\end{aligned}
\label{e:two-sided-energy}
\end{equation}
The separate weak lower bounds for $E(t)$ and $E(t_0)$ do not
control their difference. We therefore regularize the limiting
equations on $[t_0,t]$.

\emph{Tangential part.}
Use $D=\partial_\theta^a$ for $0\le a<r$ and replace just the
last derivative $\partial_\theta^r$ by
$D=D_\ell=\Delta_\ell\partial_\theta^{r-1}$ from
\eqref{e:top-wall-commutator}. For fixed $\ell\ne0$,
$DU,DB\in W^{1,\infty}(0,T;L^2)\cap L^\infty H^1$ and
$Dq\in L^\infty H^1$. Since $D$ commutes with $\mu\partial_\theta$,
the equations \eqref{e:raw} and Green's formula give, almost everywhere,
\begin{align*}
 \frac{d}{dt}\frac12\int J(|DU|^2+|DB|^2)
 &=
 \frac12\int J_t(|DU|^2+|DB|^2)
 -\int\mu J_\theta DU\cdot DB\\
 &\quad-\int J DU\cdot[D,M^T]\nabla q
       -\int Dq\, [D,P]\diamond\nabla U\\
 &\quad-\langle (Dq)|_{\Gamma_w},\lambda[D,\nu]\cdot U\rangle .
\end{align*}
Here the velocity constraint gives the second bulk commutator,
and the top trace of $Dq$ vanishes. Each term is bounded by
$C_R H(t)^2$ independently of $\ell$. Indeed, for
$(A,z)=(M^T,\nabla q)$ or $(P,\nabla U)$, using the corresponding
contraction, we have
\[
 [D_\ell,A]z=(\Delta_\ell A)S_\ell\partial_\theta^{r-1}z
       +\Delta_\ell\bigl([\partial_\theta^{r-1},A]z\bigr).
\]
The first product is bounded in $L^2$ by
$\|A_\theta\|_\infty\|z\|_{H^{r-1}}$. Inside the last quotient
the factors are in $H^{r-i}$ and $H^i$ for $1\le i\le r-1$,
so the product is in $H^1$. On the wall
\eqref{e:top-wall-commutator} bounds the second factor of the
pairing in $H^{1/2}$ by $C_R H(t)$. The inequality
$\|\Delta_\ell v\|_{H^{-1/2}}\le\|v\|_{H^{1/2}}$ on the circle gives
\[
 \|(D_\ell q)|_{\Gamma_w}\|_{H^{-1/2}}
 \le C\|q\|_{H^r}\le C_R H(t).
\]
The bound relies only on \eqref{e:pressure-bound}.
Integrate in time and then
let $\ell\to0$. At each fixed endpoint $D_\ell U\to\partial_\theta^r U$
and $D_\ell B\to\partial_\theta^r B$ in $L^2$ since the endpoint
values belong to $H^r$. Thus the absolute change of the tangential
energy is bounded by $C_R\int_{t_0}^t H(z)^2\,dz$.

\emph{Constraint part.}
Write $Z=(\mathcal RU,\mathcal RB,\mathcal DB)$ and
$\mathsf S(z_1,z_2,z_3)=(z_2,z_1,0)$. In distributions,
\eqref{e:constraint-RU}--\eqref{e:constraint-DB} hold for the limit
with $L_h$ replaced by $\partial_\theta$ and $[L_h,P]$ by $P_\theta$.
This follows by applying the Piola identities directly to
\eqref{e:raw}. For $|\alpha|\le r-1$, set $Z_\alpha=\partial^\alpha Z$.
Then
\[
 \partial_t Z_\alpha=\mu\mathsf S\partial_\theta Z_\alpha+G_\alpha,
 \qquad \|G_\alpha(t)\|_{L^2}\le C_R H(t).
\]
Indeed $G_\alpha$ consists of the differentiated sources and
$[\partial^\alpha,\mu]\mathsf S\partial_\theta Z$. Every term of the latter
has at least one derivative on $\mu$ and at most $r-1$ on $Z$.
The source estimate above applies since $P_t,P_\theta\in L^\infty H^{r-1}$.

Let $\Pi_N$ retain the Fourier modes $|k|\le N$ in $\theta$.
It commutes with $\mu\mathsf S\partial_\theta$, and
$\|\partial_\theta\Pi_N Z_\alpha\|_{L^2}\le N\|Z_\alpha\|_{L^2}$.
The projected equation therefore gives
$\Pi_N Z_\alpha\in W^{1,\infty}(0,T;L^2)$ for fixed $N$. Its continuous representative agrees at every time with
the projection of the given weakly continuous $Z_\alpha$, since
$P\in C H^{r-1}$ and the fields are weakly continuous in $H^r$.
Symmetry of $\mathsf S$ and periodicity therefore give
\[
 \frac12\frac{d}{dt}\|\Pi_N Z_\alpha\|_{L^2}^2
   =(\Pi_N Z_\alpha,\Pi_N G_\alpha)_{L^2},
 \qquad |(\Pi_N Z_\alpha,\Pi_N G_\alpha)_{L^2}|\le C_R H(t)^2 .
\]
Integrating and passing to the limit in the endpoint norms, then
summing over $\alpha$, gives the same bound for the absolute change
of the constraint energy. Together with $H^2\le C_0E$ this proves
the first line of \eqref{e:two-sided-energy}. It implies absolute
continuity and $|E'|\le C_R E$ almost everywhere. Gronwall's
inequality in both time directions proves the second line, including
the case of zero energy.

\emph{Strong continuity of the fields.}
For a pair $V=(V_1,V_2)$ define $\mathcal A(t)V$ to consist of
$\sqrt{J(t)/2}\,\partial_\theta^a V$ for $0\le a\le r$ and
$\mathcal R(t)V_i,\mathcal D(t)V_i$ for $i=1,2$. The target
$\mathcal H$ is the product of the corresponding $L^2$ and
$H^{r-1}$ spaces with their Hilbert product norm. Here
$\mathcal D(t),\mathcal R(t)$ use $P(t)$. Including the divergence
of both fields gives, by \eqref{e:recover} and the Piola identity,
\[
 C_0^{-1}\|V\|_{H^r}\le \|\mathcal A(t)V\|_{\mathcal H}
 \le C_0\|V\|_{H^r},\qquad
 \|\mathcal A(t)(U(t),B(t))\|_{\mathcal H}^2=E(t),
\]
since $\mathcal D(t)U(t)=0$. Moreover, $X_t=u\in L^\infty H^r$
gives $P,J\in W^{1,\infty}(0,T;H^{r-1})$. The algebra bound and
$J\ge c/2$ imply
\[
 \|(\mathcal A(t)-\mathcal A(t_0))V\|_{\mathcal H}
 \le C_R |t-t_0|\,\|V\|_{H^r}.
\]
Consequently, for $V(t)=(U(t),B(t))$,
$\|\mathcal A(t_0)V(t)\|_{\mathcal H}\to\sqrt{E(t_0)}$
by \eqref{e:two-sided-energy} and the uniform field bound.
Weak continuity gives $\mathcal A(t_0)V(t)\rightharpoonup
\mathcal A(t_0)V(t_0)$ in this fixed Hilbert space. Convergence
of the norms gives strong convergence there, and the lower bound
applied to $V(t)-V(t_0)$ proves $U,B\in C H^r$.

\emph{Time continuity of the pressure.}
We now take $q(t)$ to be the solution of \eqref{e:weak} at every
time. The integrated chart gives $P,M,C\in C H^{r-1}$, and the
input regularity $u,b\in C H^{r-1}$ gives $P_t\in C H^{r-2}$ and
$\lambda,\nu_t\in C H^{r-3/2}(\Gamma_w)$ by the wall formulas.
Thus
\[
 K=P\mu\partial_\theta B\in C H^{r-1},\qquad
 f=P_t\diamond\nabla U\in C H^{r-2},\qquad
 g=\lambda U\cdot\nu_t\in C H^{r-3/2}(\Gamma_w).
\]
Write $\Delta$ for the value at $t$ minus the value at $t_0$.
With coefficient $C(t)$, the equation for $\Delta q$ has data
$\Delta K-\Delta C\nabla q(t_0)$, $\Delta f$, $\Delta g$.
Applying the estimate for general data in Lemma~\ref{L:pressure} gives
\[
 \|\Delta q\|_{H^r}\le C_R\bigl(
 \|\Delta K-\Delta C\nabla q(t_0)\|_{H^{r-1}}
 +\|\Delta f\|_{H^{r-2}}+\|\Delta g\|_{H^{r-3/2}(\Gamma_w)}\bigr).
\]
The right-hand side tends to zero since $\nabla q(t_0)\in H^{r-1}$
and $H^{r-1}$ is an algebra. Hence $q\in C H^r$. The integral
equations for \eqref{e:raw} now give $U,B\in C^1 H^{r-1}$.
\end{proof}

\section{The spatial fixed point}
\label{S:fixed-point}

We work on $\Sigma$, allowing intermediate charts that are locally invertible, and construct a contraction in $C H^s$, one Sobolev order below the uniform $H^r$ bound.

\subsection{Nonemptiness and completeness}
\label{S:complete}

For fixed data \eqref{e:data}, let $\mathcal B_R$ denote the set of pairs $(u,b)$ satisfying \eqref{e:input}, the initial conditions $(U_0,B_0/\mu)$, and $\|u\|_{L^\infty H^r}+\|b\|_{L^\infty H^r}\le R$, endowed with the metric given by the sum of the two $C([0,T];H^s)$ norms. Choose $TR$ sufficiently small as in Section~\ref{S:frozen}. A Cauchy sequence in $\mathcal B_R$ converges in $C H^s$, with the $L^\infty H^r$ bound passing by weak-star compactness. The integrated charts converge in $C H^s$, so $X_\theta=b$ passes in distributions and the wall traces converge uniformly. Because the physical wall is closed, the common $C^1$ neighborhood of the initial trace ensures that the limit still parameterizes the wall once with speed bounded away from zero, and the initial values pass as well. Thus $\mathcal B_R$ is complete.

To construct a seed in $\mathcal B_R$, set
\[
X^a(t)=X_0+\int_0^t S_z U_0\,dz.
\]
Clearly $X_t^a=S_t U_0$. Since $\partial_\theta(S_z U_0)=\partial_z(S_z U_0)$, integrating in $z$ gives
\[
X_\theta^a(t)=X_{0,\theta}+\int_0^t \partial_z(S_z U_0)\,dz
=B_0/\mu+S_t U_0-U_0.
\]
Let $\pi$ be the smooth nearest-point projection in a fixed tubular neighborhood of the wall, and set $d=\pi(X^a|_{\Gamma_w})-X^a|_{\Gamma_w}$ using a local displacement in the periodic direction. Let $E$ be the linear trace extension with horizontal Fourier multiplier $\chi(y)e^{-\langle k\rangle y}$, where $y=1+\psi$, $\langle k\rangle=(1+k^2)^{1/2}$ for the horizontal Fourier mode $k\in\mathbb Z$, and $\chi=1$ near $y=0$ with support in a wall collar. Integrating the squared derivatives of the multiplier gives $E:H^{m-1/2}(\Gamma_w)\to H^m(\Sigma)$ for $1\le m\le r$, and $E$ commutes with $\partial_\theta$ and $\partial_t$. Define $X^{\mathrm{seed}}=X^a+Ed$, so that $X^{\mathrm{seed}}|_{\Gamma_w}=X^a|_{\Gamma_w}+d=\pi(X^a|_{\Gamma_w})\in\Gamma_w$. By the chain rule,
\[
d_t=\bigl(D\pi(X^a|_{\Gamma_w})-I\bigr)X_t^a|_{\Gamma_w},\qquad
d_\theta=\bigl(D\pi(X^a|_{\Gamma_w})-I\bigr)X_\theta^a|_{\Gamma_w}.
\]
Both traces are continuous in $H^{r-1/2}(\Gamma_w)$ with norms bounded by a data constant. At $t=0$, $X^a(0)|_{\Gamma_w}=X_0|_{\Gamma_w}\in\Gamma_w$, so $D\pi(X_0|_{\Gamma_w})$ is the orthogonal projection onto the wall tangent line; since $U_0|_{\Gamma_w}$ and $X_{0,\theta}|_{\Gamma_w}=B_0/\mu|_{\Gamma_w}$ are tangent to $\Gamma_w$, both $d_t(0)$ and $d_\theta(0)$ vanish. Setting $(u,b)=(X_t^{\mathrm{seed}},X_\theta^{\mathrm{seed}})=(X_t^a+Ed_t,X_\theta^a+Ed_\theta)$ therefore matches the initial data $(U_0,B_0/\mu)$ and satisfies $X^{\mathrm{seed}}=X_0+\int_0^t u$ and $X_\theta^{\mathrm{seed}}=b$ because $E$ commutes with $\partial_t$ and $\partial_\theta$. The projected wall trace is $C^1$ close to the initial trace
since $\|X^a-X_0\|_{H^r}\le t\|U_0\|_{H^r}$, so its speed remains
nonzero and its degree is unchanged. The resulting seed is bounded by $C_{\mathrm{seed}}$ independently of
$R$ on a data-dependent short interval.

\subsection{Transport along magnetic circles}
\label{S:magnetic-transport}

We next establish Sobolev bounds on $\Sigma$ for horizontal shifts whose
speed varies with $\psi$, together with the resulting Duhamel estimate
for diagonal transport equations.

\begin{lemma}[Uniform composition by variable-frequency shifts]
\label{L:variable-shift}
Let $r\ge4$, $s=r-1$, and
$\mu\in H^r((-1,0))$ with
$\|\mu\|_{H^r}\le R_\mu$. For $|t|\le1$, define
\[
 \Phi_t^\pm(\theta,\psi)
       =(\theta\pm t\mu(\psi),\psi)
\]
on $\Sigma$. Then, for every
$0\le m\le s-1=r-2$,
\[
 \|f\circ\Phi_t^\pm\|_{H^m(\Sigma)}
       \le C(R_\mu,r)\|f\|_{H^m(\Sigma)},
\]
uniformly in $t$ and in the sign. The inverse maps are
$\Phi_{-t}^\pm$, and satisfy the same estimate.
\end{lemma}

\begin{proof}
The one-dimensional embedding gives a $C^1$ shear with
\[
 D\Phi_t^\pm=
 \begin{pmatrix}1&\pm t\mu'(\psi)\\0&1\end{pmatrix},
 \qquad \det D\Phi_t^\pm=1.
\]
First take an integer $m$ and a smooth $f$. The first derivatives are
\[
 \partial_\theta(f\circ\Phi_t^\pm)
       =(\partial_\theta f)\circ\Phi_t^\pm,\qquad
 \partial_\psi(f\circ\Phi_t^\pm)
       =(\partial_\psi f
          \pm t\mu'\partial_\theta f)\circ\Phi_t^\pm.
\]
For a derivative $\partial_\theta^p\partial_\psi^q$ with
$p+q\le m$, repeated differentiation gives terms of the form
\[
 c\,t^\ell
 \bigl(\partial_\psi^{j_1}\mu\bigr)\cdots
 \bigl(\partial_\psi^{j_\ell}\mu\bigr)
 \bigl(\partial_\theta^\alpha
       \partial_\psi^\beta f\bigr)\circ\Phi_t^\pm,
 \qquad
 \alpha=p+\ell,\quad \beta+\sum_{k=1}^{\ell}j_k=q .
\]
Each of the $\ell$ differentiated shifts contributes one
$\theta$ derivative of $f$ and consumes $j_k\ge1$ of the
$q$ transverse derivatives. Thus $\alpha+\beta\le p+q$,
and every $j_k\le q$. For $\ell=0$ the product is empty.
Since $m\le r-2$,
each derivative $\partial_\psi^{j_k}\mu$ occurring
here belongs to $H^{r-j_k}(-1,0)$ with
$r-j_k\ge2$ whenever $j_k\le m$.
In one dimension these factors are bounded in $L^\infty$,
with bounds controlled by $R_\mu$. The product of these
coefficients is therefore bounded in $L^\infty$.
The change of variables under $\Phi_t^\pm$, whose
Jacobian is one, preserves the $L^2$ norm of the
composed derivative of $f$. Summing over derivatives
of order at most $m$ proves the estimate for smooth
$f$. Density extends it to all $f\in H^m(\Sigma)$.
Interpolation between adjacent integer orders yields the same bound
for noninteger $m$. The inverse assertion follows by replacing $t$ by $-t$.
\end{proof}

\begin{lemma}[Duhamel estimate for the diagonal curl system]
\label{L:variable-shift-duhamel}
Let $m=s-1$, $0<T\le1$, and suppose
\[
 \partial_t z_\pm\mp\mu(\psi)\partial_\theta z_\pm
       =F_\pm,\qquad z_\pm(0)=z_{\pm,0},
\]
with $z_{\pm,0}\in H^m(\Sigma)$ and
$F_\pm\in L^1(0,T;H^m(\Sigma))$. Then
\[
 \|z_\pm\|_{L^\infty(0,T;H^m)}
 \le C(R_\mu,r)\left(
 \|z_{\pm,0}\|_{H^m}
 +\|F_\pm\|_{L^1(0,T;H^m)}
 \right).
\]
The estimate holds for distributional solutions in
$C([0,T];H^{m-1})\cap L^\infty(0,T;H^m)$.
\end{lemma}

\begin{proof}
For smooth data, integration along the characteristics gives
\[
 z_\pm(t)=z_{\pm,0}\circ\Phi_t^\pm
       +\int_0^t F_\pm(\tau)\circ
          \Phi_{t-\tau}^\pm\,d\tau,
\]
with the sign chosen according to the transport equation.
Lemma~\ref{L:variable-shift} and Minkowski's inequality
give the stated bound. The shifts act strongly continuously
on $H^m$ by density, the chain rule above and the uniform
bound. Approximation of data in $H^m$ and $L^1 H^m$ thus
gives the displayed formula in $C H^m$; the equation passes
to distributions. For uniqueness take the $\theta$-Fourier
coefficients of a solution $v$ with zero data and source.
Each coefficient solves
$\partial_t v_j=\pm ij\mu v_j$ in distributions with
values in $L^2(-1,0)$. Its right-hand side is in
$L^\infty_t L^2_\psi$ for each fixed $j$, so it has an
absolutely continuous representative with the prescribed
zero initial value. Multiplication by $e^{\mp ijt\mu}$
gives zero time derivative, hence $v_j=0$ for every $j$.
This identifies every solution in the stated class.
\end{proof}

\subsection{Stability of the raw solution}

Consider two sets of initial data and frequencies satisfying the uniform bounds and nondegeneracy of Section~\ref{S:frozen} with a common physical wall. Mark the second set with primes, and denote input differences by $\Delta$ and raw output differences by $\delta$. Take the initial charts close in $C^1$ using consistent lifts, and put
\[
I=\|\Delta X_0\|_{H^s}+\|(\Delta U_0,\Delta B_0)\|_{H^s}
+\|\Delta\mu\|_{H^s(-1,0)}.
\]
Let $Y$ be the sum of the two $C H^s$ norms of the input differences, and $Z$ the corresponding sum for the raw fields $(U,B)$. Constants $C_R$ are uniform for $T\le 1$. For $L=F,P,M,C$,
\begin{align}
	\|\Delta L\|_{H^{s-1}}&\le C_R(I+TY),\qquad
	\|\partial_\theta^i\Delta L\|_{H^{s-i}}\le C_R(I+Y)
	\quad(1\le i\le s),\label{e:diff}\\
	\|\sigma-\sigma'\|_{H^{s+1/2}(\Gamma_w)}&\le C_R(I+Y),\qquad
	\|\sigma-\sigma'\|_{H^{s-1/2}(\Gamma_w)}\le C_R(I+TY).
	\label{e:phase}
\end{align}
To prove \eqref{e:diff}, write $\Delta F=\Delta F_0+\int_0^t\nabla\Delta u$, which bounds $\|\Delta F\|_{H^{s-1}}\le C_R(I+TY)$, while $\partial_\theta\Delta F=\nabla\Delta b$ gives $\|\partial_\theta\Delta F\|_{H^{s-1}}\le C_R Y$. Using the algebraic identities
\[
 \Delta M=-M(\Delta F)M',\qquad
 \Delta P=(\Delta J)M+J'\Delta M,\qquad
 \Delta C=(\Delta P)M^T+P'(\Delta M)^T
\]
and the algebra property of $H^{s-1}(\Sigma)$ yields the undifferentiated bounds in \eqref{e:diff}. Differentiating these identities tangentially $i$ times ($1\le i\le s$), applying Lemma~\ref{L:tangential-chart} to the individual matrices, and using $\partial_\theta^j\Delta F=\partial_\theta^{j-1}\nabla\Delta b\in H^{s-j}$ gives the second bound in \eqref{e:diff}.

For \eqref{e:phase} choose nearby initial wall lifts on common
arclength patches and continue them in time. The fixed tubular neighborhood allows us to extend
each local inverse arclength smoothly to nearby points.
Composition with the integrated wall traces gives the lower norm.
For the higher norm use
\[
 \partial_\theta(\sigma-\sigma')
    =\Delta b\cdot\tau+b'\cdot(\tau-\tau'),\qquad
 \|\tau-\tau'\|_{H^{s-1/2}}\le C_R\|\sigma-\sigma'\|_{H^{s-1/2}}
\]
on the wall. The difference of lifts is periodic since the degrees
agree. Its mean is controlled by the lower norm, giving the gain
of one derivative without differentiating an input difference.

\begin{proposition}[Spatial stability with varying initial data]
	\label{P:raw-stab}
	Under the hypotheses above, on a uniform sufficiently short interval $[0,T]$ the raw solutions satisfy
	\begin{equation}
		Z\le C_R I+C_R\sqrt T\,Y.
		\label{e:rawstab}
	\end{equation}
\end{proposition}
\begin{proof}
Write $s=r-1$, $k=s-1$ and $N=I+Y+Z$. All differences
are unprimed minus primed. In particular,
$\delta q=q-q'$ has zero upper trace. We use the uniform
bounds of Theorem~\ref{T:frozen} for each individual solution.

\emph{The pressure difference.}
Subtract \eqref{e:weak}, retaining $C$ on the left. The three
data on the right, in the order and with the signs of
\eqref{e:weak}, are specified by
\begin{align*}
 K_d&=P\mu\,\partial_\theta\delta B+
       (P\mu-P'\mu')\partial_\theta B'-\Delta C\nabla q',\\
 f_d&=P_t\diamond\nabla\delta U+
       \Delta P_t\diamond\nabla U',\\
 g_d&=\delta U\cdot u_\theta^\perp+
       U'\cdot(\partial_\theta\Delta u)^\perp .
\end{align*}
Indeed $g=U\cdot n_t$ on the wall since $U\cdot\nu=0$
and $n=\lambda\nu$. The adjugate is linear in dimension two,
so $\Delta P_t=\operatorname{adj}(\nabla\Delta u)$.
By \eqref{e:diff}, $P\mu-P'\mu'=\Delta P\,\mu+P'\Delta\mu$
and $\Delta C$ are $O(C_R(I+TY))$ in $H^k$. The individual
$\nabla q'$ and $\partial_\theta B'$ are bounded in $H^s$.
As $k\ge2$, multiplication in $H^k(\Sigma)$ gives
$\|K_d,f_d\|_{H^k}\le C_RN$. On the wall,
$\partial_\theta\Delta u$ is in $H^{k-1/2}$ by the trace
of $\Delta u\in H^s$. This space is an algebra since
$k-1/2\ge3/2$, whence $\|g_d\|_{H^{k-1/2}}\le C_RN$.

Testing the difference equation by $\delta q$ gives the
$H^1$ bound. To recover its higher derivatives, put
$W_d=M^T\nabla\delta q$. Then
$\mathcal DW_d=f_d+\operatorname{div}K_d$ and
$\mathcal RW_d=0$. For $1\le m\le k$, the tangential energy
argument of \eqref{e:pressure-tangential} bounds
$\nabla\partial_\theta^m\delta q$ in $L^2$ by
$C_R(N+\|W_d\|_{H^{m-1}})$: the three data required are
$\partial_\theta^m K_d\in L^2$, $f_d\in H^{m-1}$ and
$g_d\in H^{m-1/2}$. Commuting $M^T$ through
$\partial_\theta^m$ costs only the lower-order norm, using
$\nabla\delta q=F^T W_d$ and Lemma~\ref{L:tangential-chart}.
Since $\operatorname{div}K_d\in H^{k-1}$, \eqref{e:recover}
now bounds $W_d$ in $H^m$. Induction and the zero upper
trace give
\begin{equation}
 \|\delta q\|_{H^s}+\|W_d\|_{H^{s-1}}\le C_R N .
 \label{e:press-diff}
\end{equation}

\emph{Horizontal energy.}
Put $G_U=(\Delta\mu)\partial_\theta B'$ and
$G_B=(\Delta\mu)\partial_\theta U'$. Both have $H^s$ norm
at most $C_R I$. The difference equations read
\begin{align*}
 \delta U_t&=\mu\partial_\theta\delta B-W_d
              -\Delta M^T\nabla q'+G_U,\\
 \delta B_t&=\mu\partial_\theta\delta U+G_B .
\end{align*}
Use the horizontal part of \eqref{e:energy} at orders
$0\le a\le s$ on $(\delta U,\delta B)$ and denote it by
$E_\parallel$. For $D=\partial_\theta^a$, the two principal
terms combine into $-\int_\Sigma\mu J_\theta
D\delta U\cdot D\delta B$. This term and the derivative of
the weight are bounded by $C_RZ^2$.

In $D(\Delta M^T\nabla q')$ the term with all derivatives on
$q'$ is bounded by $\|\Delta M\|_\infty\|q'\|_{H^{s+1}}$.
For $i\ge1$ derivatives on the coefficient, the factors
are in $H^{s-i}$ and $H^{s-a+i}$ by \eqref{e:diff}.
In $[D,M^T]\nabla\delta q$ the corresponding indices are
$s+1-i$ and $s-1-a+i$ by Lemma~\ref{L:tangential-chart}
and \eqref{e:press-diff}. In either sum the indices are
nonnegative and add to $2s-a>1$, giving the $L^2$ product
bound $C_RN$ in two dimensions.

For the leading pressure term apply \eqref{e:parts} to
$\delta U,\delta q$. Its bulk and lower boundary factors are
\begin{align*}
 \mathcal D(D\delta U)
   &=-D(\Delta P\diamond\nabla U')-[D,P]\diamond\nabla\delta U,\\
 n\cdot D\delta U
   &=-\lambda\{D(U'\cdot\Delta\nu)+[D,\nu]\cdot\delta U\}.
\end{align*}
Here $\Delta\nu=\nu-\nu'$, and $[D,\nu]\cdot V$
means $D(\nu\cdot V)-\nu\cdot DV$. The bulk factors have
the same Leibniz allocations as the two pressure products
above, giving $C_RN$ in $L^2$. By \eqref{e:phase},
$\|\Delta\nu\|_{H^{s+1/2}(\Gamma_w)}\le C_R(I+Y)$, and
the trace of $U'$ is bounded at the same order.
In the wall commutator, for $1\le i\le a$, the factors
$\partial_\theta^i\nu$ and
$\partial_\theta^{a-i}\delta U$ lie in
$H^{s+3/2-i}$ and $H^{s-1/2-a+i}$, respectively.
The first index is at least $3/2$ and the second at
least $1/2$; the product is bounded in $H^{1/2}$.
Multiplication by $\lambda$ preserves this space. On the
pressure side we use the tangential derivative of the trace:
\[
 \|D(\delta q|_{\Gamma_w})\|_{H^{-1/2}}
 \le C\|\delta q|_{\Gamma_w}\|_{H^{s-1/2}}
 \le C_RN .
\]
The top boundary term vanishes. Each individual pressure
and field is bounded in $H^{s+1}$, so at almost every time
Green's formula applies before the difference is estimated
in the weaker norms. The field time derivatives belong to
$L^\infty H^s$, justifying the energy identity in time.
Consequently
\begin{equation}
 \sup_{0\le t\le T}E_\parallel(t)
 \le C_R(I^2+TN^2).
 \label{e:raw-horizontal-2c}
\end{equation}

\emph{Divergence and curl.}
For a vector field $V$ define the first-order commutators
\begin{align*}
 A(V)&=-\mu P_\theta\diamond\nabla V
               +\mu_\psi n\cdot\partial_\theta V,\\
 H(V)&=P_t\diamond\nabla V .
\end{align*}
Both map $H^s$ to $H^k$ with norm at most $C_R$, by
Lemma~\ref{L:tangential-chart} and the algebra property
of $H^k$. In particular
$\mathcal D(\mu\partial_\theta V)
=\mu\partial_\theta\mathcal DV+A(V)$.
The constraint $\mathcal D\delta U=-\Delta P\diamond\nabla U'$
immediately gives
$\|\mathcal D\delta U\|_{H^k}\le C_R(I+TY)$.
Writing $d_B=\mathcal D\delta B$, differentiation gives
\begin{equation}
 (d_B)_t=H(\delta B)+A(\delta U)
  -\mu\partial_\theta(\Delta P\diamond\nabla U')
  +\mathcal DG_B .
 \label{e:raw-div-2c}
\end{equation}
In the differentiated product,
$\partial_\theta\Delta P$ in $H^k$ costs $C_R(I+Y)$,
whereas $\Delta P$ in $H^k$ costs $C_R(I+TY)$;
$\nabla U'$ and $\partial_\theta\nabla U'$ are bounded
in $H^s$ and $H^k$. Thus $\|(d_B)_t\|_{H^k}\le C_RN$.

Let $c_U=\mathcal R\delta U$, $c_B=\mathcal R\delta B$,
and $W'=M'^T\nabla q'$. The curl sources are given by
\begin{align}
 (c_U)_t-\mu\partial_\theta c_B
 &= A(\delta B^\perp)+H(\delta U^\perp)
       +\mathcal RG_U+(\mathcal R-\mathcal R')W',
       \label{e:raw-curl-u-2c}\\
 (c_B)_t-\mu\partial_\theta c_U
 &= A(\delta U^\perp)+H(\delta B^\perp)
       +\mathcal RG_B .
       \label{e:raw-curl-b-2c}
\end{align}
Indeed $\mathcal R(M^T\nabla p)=0$ for every scalar $p$,
and $\mathcal R'W'=0$. Therefore the pressure remainder is
$\Delta P\diamond\nabla (W')^\perp$, bounded by
$C_R(I+TY)$ in $H^k$ using $W'\in H^s$. The terms
$\mathcal RG_U,\mathcal RG_B$ are $O(C_R I)$ there.
The four terms containing $\delta U,\delta B$ cost $C_R Z$.
All identities hold in distributions by the Piola identity
and the stated Sobolev bounds.

Initially $c_U,c_B,d_B$ are contractions of $P(0)$ with
gradients of the initial field differences (rotated for the
curls), so their $H^k$ norms are bounded by $C_R I$.
Integrate \eqref{e:raw-div-2c} and apply
Lemma~\ref{L:variable-shift-duhamel} to $z_\pm=c_U\pm c_B$
with the sum and difference of the two sources. This gives
\[
 \sup_{0\le t\le T}\|(c_U,c_B,d_B)(t)\|_{H^k}
 \le C_R(I+TN).
\]
The inputs give $P\in C H^k$ and the raw fields are in
$C H^s$, so these constraints have the initial traces used
in the transport formula. Finally \eqref{e:recover} at
$m=s$, \eqref{e:raw-horizontal-2c}, and the bound for
$\mathcal D\delta U$ yield
\[
 Z\le C_R I+C_R\{\sqrt T\,N+TN+TY\}.
\]
For $T\le1$, $Y\le N$ absorbs the last two time factors
into a multiple of $\sqrt T\,N$. Choosing $T$ so that the
coefficient of $Z$ on the right is at most $1/2$ proves
\eqref{e:rawstab}.
\end{proof}

\subsection{Return to the physical wall and fixed point}

To return the integrated raw velocity to the wall, define
\begin{equation}
	\begin{aligned}
		X^o&=X_0+\int_0^t U,\quad w=U\cdot\tau,\quad
		\widehat\sigma=\sigma_0+\int_0^t w,\qquad
		d=\gamma(\widehat\sigma)-X^o|_{\Gamma_w},\\
		X^c&=X^o+Ed,\qquad
		\mathcal T_c(u,b)=(U+Ed_t,\ B/\mu+Ed_\theta),
	\end{aligned}
	\label{e:map}
\end{equation}
Here $d$ is a periodic displacement taken in consistent lifts and $E$ is
the collar extension of Section~\ref{S:complete}. Write $V=B/\mu$. The frozen equations
give $V_t=U_\theta$ and $V(0)=X_{0,\theta}$, hence $X^o_\theta=V$.
In particular, the two returned fields in \eqref{e:map} are $X^c_t$ and
$X^c_\theta$, and $X^c|_{\Gamma_w}=\gamma(\widehat\sigma)$.

\begin{lemma}[Wall correction for fixed initial data]
\label{L:wall-correction}
For a frozen input in $\mathcal B_R$, the correction satisfies
\begin{equation}
 \|(Ed_t,Ed_\theta)\|_{L^\infty H^r}\le C_R T,\qquad
 (Ed_t,Ed_\theta)\in C([0,T];H^s),\qquad
 (d_t,d_\theta)(0)=0 .
 \label{e:wall-high}
\end{equation}
For two such inputs with common data and frequency, write $[f]=f-f'$
for the difference of any wall quantity. With $Y$ and $Z$ the input
and raw solution distances of Proposition~\ref{P:raw-stab},
\begin{equation}
 \|(E[d_t],E[d_\theta])\|_{C H^s}\le C_R T(Y+Z).
 \label{e:wall-low}
\end{equation}
\end{lemma}
\begin{proof}
Set $a=r-\tfrac12$, $b_*=s-\tfrac12$, and
$|\cdot|_j=\|\cdot\|_{H^j(\Gamma_w)}$ for either boundary
index $j$. The trace theorem and \eqref{e:wall-unit} bound the
individual traces of $U,V,u,b,\tau,\nu$ in $L^\infty H^a$.
They are continuous in $H^{b_*}$. In the frame of the input chart,
write
\[
 U=w\tau,\qquad V=\beta\tau+\eta\nu,\qquad
 A=\kappa(\sigma)\lambda,\qquad \omega=\kappa(\sigma)v .
\]
Raw wall tangency gives the first identity. Since
$\tau_\theta=A\nu$, $\tau_t=\omega\nu$, and $\nu_t=-\omega\tau$, we have
on $\Gamma_w$ both
\[
 \partial_t(V|_{\Gamma_w})=(\beta_t-\omega\eta)\tau+(\eta_t+\omega\beta)\nu
\]
and, since $V_t|_{\Gamma_w}=\partial_\theta(U|_{\Gamma_w})$ (as the trace and $\partial_\theta$ commute and $V_t\in L^\infty H^s$),
\[
 \partial_t(V|_{\Gamma_w})=\partial_\theta(w\tau)=w_\theta\tau+Aw\nu .
\]
Equating the $\tau$- and $\nu$-components yields
\[
 \beta_t=w_\theta+\omega\eta,\qquad
 \eta_t=Aw-\omega\beta .
\]
Put $h=\widehat\sigma_\theta-\beta$ and $p=\widehat\sigma-\sigma$.
Since $\widehat\sigma_t=w$ implies $\widehat\sigma_{\theta t}=w_\theta$,
the $w_\theta$ terms cancel in $h_t=\widehat\sigma_{\theta t}-\beta_t=-\omega\eta$,
and using $\sigma_t=v$ gives the three equations
\begin{equation}
 \eta_t=Aw-\omega\beta,\qquad h_t=-\omega\eta,\qquad p_t=w-v .
 \label{e:wall-odes}
\end{equation}
At $t=0$,
$V=b=\lambda\tau$ and $\widehat\sigma=\sigma=\sigma_0$, so all
three initial values vanish. The identities first hold in distributions
on the wall. Each right-hand side is bounded in $H^a$ by the trace
bounds and the one-dimensional algebra property. Time integration gives
\[
 |(\eta,h,p)(t)|_a\le C_R t,\qquad
 |\widehat\sigma_\theta(t)|_a=|\beta(t)+h(t)|_a\le C_R .
\]
Here $h$ is initially defined at the lower index $b_*$.
Because the $w_\theta$ terms cancel, its integral representation
belongs to $H^a$. Also $\beta=V\cdot\tau$ is continuous in $H^a$
by Theorem~\ref{T:frozen} and $X\in C H^r$. The equality
$\widehat\sigma_\theta=\beta+h$ thus holds at every time at this
higher index.

Let $K=\gamma'(\widehat\sigma)-\gamma'(\sigma)$. Differentiating $d=\gamma(\widehat\sigma)-X^o|_{\Gamma_w}$ using $X^o_t|_{\Gamma_w}=U|_{\Gamma_w}=w\tau$, $X^o_\theta|_{\Gamma_w}=V|_{\Gamma_w}=\beta\tau+\eta\nu$, and $\gamma'(\sigma)=\tau$ gives
\begin{equation}
\begin{aligned}
 d_t&=\gamma'(\widehat\sigma)w-w\tau=Kw,\\
 d_\theta&=\gamma'(\widehat\sigma)\widehat\sigma_\theta-(\beta\tau+\eta\nu)
          =K\,\widehat\sigma_\theta+\tau(\widehat\sigma_\theta-\beta)-\nu\eta
          =K\,\widehat\sigma_\theta+\tau h-\nu\eta,
\end{aligned}
 \label{e:wall-defect}
\end{equation}
where $K=p\int_0^1\gamma''(\sigma+\xi p)\,d\xi$ by the fundamental theorem of calculus.
All compositions of wall coefficients use smooth arclength-periodic
functions; the phases themselves are measured by their displacement
from a fixed lift. Sobolev composition on bounded sets gives a
uniform $H^a$ bound for the averaged factor in $K$. Thus
$|(d_t,d_\theta)(t)|_a\le C_R t$, with both traces continuous at the
lower index $b_*$.

For the pair estimate put $N=Y+Z$. Since
$\lambda=b\cdot\tau$, $v=u\cdot\tau$, $w=U\cdot\tau$,
$\beta=V\cdot\tau$ and $\eta=V\cdot\nu$, the trace theorem,
\eqref{e:phase} with $I=0$, and the common multiplier $1/\mu$ give
\[
 |([A],[\omega],[v],[\tau],[\nu])|_{b_*}\le C_RY,\qquad
 |([w],[\beta],[\eta])|_{b_*}\le C_R N .
\]
For example $[A]=[\kappa(\sigma)]\lambda+
\kappa(\sigma')[\lambda]$ and $[w]=[U]\cdot\tau+U'\cdot[\tau]$.
Subtracting \eqref{e:wall-odes} now gives
\begin{align*}
 [\eta]_t&=[A]w+A'[w]-[\omega]\beta-\omega'[\beta],\\
 [h]_t&=-[\omega]\eta-\omega'[\eta],\qquad
 [p]_t=[w]-[v].
\end{align*}
The right-hand sides are bounded in $H^{b_*}$ by $C_RN$.
Integrating from zero improves the bound for $[\eta]$ and gives
\[
 |([\eta],[h],[p])(t)|_{b_*}\le C_R tN,\qquad
 |[\widehat\sigma_\theta](t)|_{b_*}\le C_R N .
\]
For $L=\int_0^1\gamma''(\sigma+\xi p)\,d\xi$, the mean value formula
for $\gamma''$ and multiplication in $H^{b_*}$ give
$|[L]|_{b_*}\le C_R(|[\sigma]|_{b_*}+|[p]|_{b_*})$.
Here $|[\sigma]|_{b_*}\le C_R T Y$ by \eqref{e:phase}.
Consequently $[K]=[p]L+p'[L]$ has norm at most $C_R tN$
for $T\le1$. In the two products $Kw$ and $K\widehat\sigma_\theta$
of \eqref{e:wall-defect}, either $[K]$ contributes $C_R tN$ or
$K'$ contributes $C_R t$ times a difference bounded by $C_RN$.
The products $\tau h$ and $\nu\eta$ obey the same bound since
$h,\eta$ and their differences satisfy the integral estimates above.
It follows that
\[
 |([d_t],[d_\theta])(t)|_{b_*}\le C_R tN .
\]
Finally $E:H^{m-1/2}(\Gamma_w)\to H^m(\Sigma)$ is the fixed
bounded linear extension for both inputs, with wall trace equal to
the identity. Taking $m=r$ for the single-input bound and $m=s$ for
the continuous difference bound proves \eqref{e:wall-high}
and \eqref{e:wall-low}.
\end{proof}

\begin{theorem}[Spatial fixed point on the closed strip]
	\label{T:fixed-point}
	For the data \eqref{e:data} with the stated compatibility, the map \eqref{e:map} has a unique fixed point in $\mathcal B_R$ for suitable $R$ and $T>0$. The solution fields and chart satisfy
	\begin{equation}
		\begin{aligned}
			&X_t=U,\quad \mu X_\theta=B,\quad
			U_t=\mu B_\theta-M^T\nabla q,\quad B_t=\mu U_\theta,\\
			&J=J_0,\quad\mathcal D U=0,\quad
			\mathcal D B=\mu\partial_\theta J_0,\quad q|_{\Gamma_f}=0,
		\end{aligned}
		\label{e:exact}
	\end{equation}
	with both fields tangent on the physical wall. The fields and pressure belong to $C([0,T];H^r)$, $U,B\in C^1([0,T];H^{r-1})$, and the existence time $T$ depends only on the data bounds, nondegeneracy, and fixed wall geometry.
\end{theorem}
\begin{proof}
Choose a data constant $C_*$ such that \eqref{e:radius} bounds the
sum of the $L^\infty H^r$ norms of $U,V=B/\mu$ by
$C_*e^{C_RT}$. This includes the multiplier norm of $1/\mu$.
First fix $R>4(1+C_{\mathrm{seed}}+C_*)$. Then restrict $T$ to the seed
interval and coefficient neighborhood, with $e^{C_RT}\le2$ and the
right-hand side of \eqref{e:wall-high} at most $R/4$.
Thus the returned fields have the required radius and initial values.
Their integrated chart is $X^c$ and its wall trace is
$\gamma(\widehat\sigma)$. This trace has the initial degree and
nonzero speed: $\widehat\sigma_\theta-\sigma_{0,\theta}
=\int_0^t w_\theta$ is $O(C_R T)$ in $H^{r-3/2}(\Gamma_w)$,
hence in $L^\infty$. Decrease $T$ using the positive lower bound for
$|\sigma_{0,\theta}|$. Together with continuity in $H^s$, this proves
$\mathcal T_c(\mathcal B_R)\subset\mathcal B_R$.

For fixed data, \eqref{e:wall-low} bounds the distance between
returned pairs by $C_\mu Z+C_RT(Y+Z)$, where $C_\mu$ accounts for
the magnetic normalization. Proposition~\ref{P:raw-stab} gives
$Z\le C_R\sqrt{T}\,Y$. Hence the Lipschitz constant is at most
$C_R(\sqrt T+T+T^{3/2})$, and can be made less than $1/2$ with
$R$ fixed. Every constant and threshold in this construction depends
only on the uniform strip data bounds, nondegeneracy constants, and the
fixed wall geometry.
Completeness and the seed from Section~\ref{S:complete} yield a unique
fixed input $(u,b)$ by Banach's theorem.

To identify its raw output $(U,B)$, first use only the fixed-point
identities $u=U+Ed_t$, $b=V+Ed_\theta$. Integrating the first and
using $d(0)=0$ gives $X=X^c$, hence
$\gamma(\sigma)=X|_{\Gamma_w}=\gamma(\widehat\sigma)$. Since the
wall is embedded and $\gamma$ parameterizes it once, the two lifts
differ by an integer multiple of the wall length. This integer is
continuous and initially zero. Thus $\widehat\sigma=\sigma$,
the tangent difference $K$ in \eqref{e:wall-defect} vanishes,
and that identity gives $d_t=0$. Integration gives
$d=0$ on the wall, hence also $d_\theta=0$ and $Ed=0$ throughout
the strip. Therefore $u=U$, $b=V$ and $X_t=U$, $B=\mu X_\theta$.
The velocity and magnetic field are tangent to the wall by
$U\cdot\nu=0$ and $X_\theta|_{\Gamma_w}=\lambda\tau$.
Jacobi's formula gives $J_t=P\diamond\nabla U=\mathcal D U=0$, so
$J=J_0$, and $P X_\theta=J M F e_\theta=J e_\theta$ gives
$\mathcal D B=\operatorname{div}(\mu P X_\theta)=\operatorname{div}(\mu J e_\theta)
=\mu\partial_\theta J_0$. Because $(U,B,q)$ satisfies \eqref{e:weak}
and \eqref{e:raw} on the coefficient chart $X$ generated by
$(u,b)=(U,B/\mu)$, Theorem~\ref{T:frozen} gives the evolution equations
$U_t=\mu B_\theta-M^T\nabla q$ and $B_t=\mu U_\theta$, the constraint
$\mathcal D U=0$, and the upper pressure trace $q|_{\Gamma_f}=0$ in
\eqref{e:exact}.

The time regularity of $U,B,q$ follows from Theorem~\ref{T:frozen}.
In particular $X\in C^1 H^r$ since $X_t=U$.
\end{proof}

\begin{corollary}[Dependence on the data in material coordinates]
	\label{C:dep}
	For two solutions of Theorem~\ref{T:fixed-point} satisfying the
	uniform bounds and close initial charts of Proposition~\ref{P:raw-stab},
	on a sufficiently short common interval we have
	\begin{equation}
		\|(\delta X,\delta U,\delta B,\delta q)\|_{C H^s}\le C_R I.
		\label{e:dep}
	\end{equation}
	Consequently, the fields, charts, and pressures converge in $C H^{r-\delta}$ for every $0<\delta<1$ as $I\to 0$ under uniform top-order bounds.
\end{corollary}
\begin{proof}
	Each solution is its own raw output for the input $(U,B/\mu)$. The product rule and $\inf\mu>0$ give $Y\le C_R(Z+I)$. Applying \eqref{e:rawstab} and shortening the common interval to absorb the $\sqrt T\,Z$ term yields $Z\le C_R I$, hence $N=I+Y+Z\le C_R I$. Integrating $X_t=U$ gives the chart estimate, while \eqref{e:press-diff} bounds $\delta q$ by $C_R I$ at almost every time; continuity in $H^s$ extends this bound to $[0,T]$. Interpolation with the uniform $H^r$ bounds gives convergence in $C H^{r-\delta}$.
\end{proof}

\section{Magnetic coordinates and formation of the contact arc}
\label{S:contact}

\subsection{Coordinates on the resolved annulus}

We use the physical components of the fields on each sheet of $S$.
Let $H$ be the vector field on $S$ with $d\iota\,H=b_s$ and set
$\omega=\iota^*(dx_1\wedge dx_2)$, orienting $S$ by this form.
We write $\mathbf i_H$ for contraction with $H$. A single sign
$\epsilon_b$ can be chosen for the magnetic field since
\eqref{e:physical-mhd} is invariant under $b\mapsto-b$.

\begin{lemma}[Coordinates adapted to the given field]
\label{L:chart}
Under the hypotheses of Section~\ref{S:terminal-data}, the flux form
$\mathbf i_H\omega$ has a primitive $\Phi\in H^{r+1}(S)$ that is
constant on each boundary component and takes distinct values
$\Phi_w,\Phi_f$ on the wall and upper boundary. Put
$c_\Phi=|\Phi_f-\Phi_w|>0$, and let $\mathcal L_\psi$ be the level set
on which $(\Phi-\Phi_w)/(\Phi_f-\Phi_w)-1=\psi$ for $\psi\in[-1,0]$.
There exists an $H^r$ diffeomorphism $Z$ of the closed strip onto $S$
taking each horizontal circle onto $\mathcal L_\psi$. For
$\epsilon_b=\operatorname{sgn}(\Phi_f-\Phi_w)$, set
\[
 X_0=\iota\circ Z,\qquad B_0=\epsilon_b b_s\circ Z,\qquad
 U_0=-u_s\circ Z .
\]
These data satisfy \eqref{e:data} and the compatibility conditions
of Theorem~\ref{T:fixed-point}, with
\begin{equation}
 \mu(\psi)=\frac{2\pi}{\displaystyle\oint_{\mathcal L_\psi}
               d\ell/|b_s|},\qquad
 \mu X_{0,\theta}=B_0,\qquad
 J_0(\psi)=\frac{c_\Phi}{\mu(\psi)}>0 .
 \label{e:flux-jacobian}
\end{equation}
Moreover, $X_{0,\theta}\in H^r(\Sigma)$ and $\partial_\theta J_0=0$.
\end{lemma}

\begin{proof}
\emph{Flux and level circles.}
In physical coordinates the form is
$-b_{s,2}\,dx_1+b_{s,1}\,dx_2$. Its exterior derivative vanishes
by $\operatorname{div}b_s=0$. The wall generates the first homology
of the annulus and the restriction of the form to its tangent is
zero. Thus all periods vanish and integration from a base point
gives $\Phi$ with $d\Phi=\mathbf i_H\omega$. Its first derivatives
are in $H^r$, so $\Phi\in H^{r+1}(S)$. Tangency makes $\Phi$
constant on each boundary component. Since $|d\Phi|=|b_s|\ge c_0$
in the induced metric, an interior extremum is impossible. Equal
boundary values would force such an extremum, hence $c_\Phi>0$.
It follows that
\[
 \varphi=\frac{\Phi-\Phi_w}{\Phi_f-\Phi_w}-1,\qquad
 -1<\varphi<0\ \text{in the interior},\qquad
 \mathbf i_{\epsilon_b H}\omega=c_\Phi\,d\varphi .
\]

Since $d\varphi\in H^r(S)\hookrightarrow C^2(S)$ for $r\ge4$, patching
locally smooth directions on which $d\varphi$ is positive via a
$C^{r+3}$ partition of unity in the atlas of $S$ yields a $C^{r+2}$
transverse field $W$. Compactness gives $d\varphi(W)\ge c_1>0$.
The field points into $S$ at the wall and out at the top.
Every trajectory from the wall reaches the top within time $1/c_1$,
and the backward trajectory from every interior point reaches the wall
by the same argument. Strict increase of $\varphi$ and uniqueness
of the flow give a unique point $Y(\alpha,\psi)$ on each trajectory
at level $\psi$, where $\alpha$ is a smooth periodic wall parameter.
In particular each level is one circle, including the levels at the
two boundaries. The two lifts of a contact point are separate points
throughout this construction.

\emph{Regularity of the transverse chart.}
We first record the Sobolev composition and inversion bounds on compact
two-dimensional coordinate patches, including boundary half-patches. Let
$F$ be a bi-Lipschitz $C^1$ diffeomorphism of class $H^m$, $m\ge4$.
Pullback by $F$ is bounded on $H^j$ for integers $0\le j\le m$.
Indeed, change of variables gives the $L^2$ bound. In
$D(f\circ F)=(Df\circ F)DF$, multiplication by $DF\in H^{m-1}$
is bounded on $H^{j-1}$ for $1\le j\le m$, proving the higher
orders by induction and smooth approximation of $f$.
For $Q=F^{-1}$, the embedding $H^m\hookrightarrow W^{2,\infty}$
and the inverse derivative formula give $Q\in W^{2,\infty}$.
Hence pullback by $Q$ is bounded through $H^2$ by the first two
chain rules. Put $R_F=(DF)^{-1}\in H^{m-1}$. If pullback by $Q$
is bounded through $H^j$ with $2\le j\le m-1$, then
$DQ=R_F\circ Q\in H^j$. Since $H^j$ is an algebra, the first
chain rule now bounds pullback through $H^{j+1}$. This proves
$Q\in H^m$ and gives uniform bounds for bounded chart norms and
bi-Lipschitz constants. All derivatives here may be taken on
one side of a boundary using density on Lipschitz patches.

In ordinary flow coordinates $(\alpha,z)$ for $W$ starting at the
wall, write $F_W(\alpha,z)$ for the point at time $z$. These are
$C^{r+2}$ coordinates by transversality at the wall and invertibility
of the flow differential. The hitting time at the upper boundary is
locally $C^{r+2}$ by transversality there. Thus in these patches
\[
 (\alpha,z)\longmapsto
      (\alpha,\varphi(F_W(\alpha,z)))
\]
has class $H^{r+1}$ and determinant at least $c_1$. Its local
inverse, followed by $F_W$, gives $Y\in H^{r+1}$ by the preceding
argument. Choose the orientation of $\alpha$ so that
$Y^*\omega=D\,d\alpha\wedge d\psi$ with $D>0$. Then $D\in H^r$
and $\inf D>0$ by compactness and full rank up to the boundary.

\emph{The normalized angle.}
Since $d\Phi=\mathbf i_H\omega$ implies $d\Phi(H)=\omega(H,H)=0$, the
field $H$ is tangent to each level circle $\mathcal L_\psi$. Writing
$(\epsilon_b H)\circ Y=a Y_\alpha$ and pulling back
$\mathbf i_{\epsilon_b H}\omega=c_\Phi\,d\varphi$ by $Y$ (with
$\varphi\circ Y=\psi$ and $Y^*\omega=D\,d\alpha\wedge d\psi$) gives
\[
 aD\,d\psi=\mathbf i_{a\partial_\alpha}(D\,d\alpha\wedge d\psi)
 =Y^*(\mathbf i_{\epsilon_b H}\omega)=c_\Phi\,d\psi,
\]
whence
\[
 (\epsilon_b H)\circ Y=aY_\alpha,\qquad aD=c_\Phi .
\]
In particular $a$ and $1/a$ are positive and bounded in $H^r$.
In the induced metric $d\ell/|b_s|=d\alpha/a$ on each level.
Set
\begin{equation}
 \mathcal P(\psi)=\int_0^{2\pi}\frac{dz}{a(z,\psi)},\qquad
 \mu=\frac{2\pi}{\mathcal P},\qquad
 \Theta(\alpha,\psi)=\mu(\psi)\int_0^\alpha\frac{dz}{a(z,\psi)} .
 \label{e:period}
\end{equation}
For $0\le j\le r$, weak differentiation under the integral and
the Cauchy--Schwarz inequality give
\[
 \|\partial_\psi^j\mathcal P\|_{L^2(-1,0)}
 \le (2\pi)^{1/2}\|\partial_\psi^j(1/a)\|_{L^2(\Sigma)} .
\]
The upper and lower bounds for $a$ give the corresponding positive
bounds for $\mathcal P$ and $\mu$, and $\mu\in H^r(-1,0)$.

The function $g=\mu/a-1$ has zero horizontal mean. The displacement
$L=\Theta-\alpha=\int_0^\alpha g(z,\psi)\,dz$ is periodic and satisfies
\[
 \|\partial_\psi^j L\|_{L^2}\le 2\pi\|\partial_\psi^j g\|_{L^2}
 \quad(0\le j\le r),\qquad
 \partial_\alpha^i\partial_\psi^j L
 =\partial_\alpha^{i-1}\partial_\psi^j g
 \quad(1\le i,\ i+j\le r).
\]
The first estimate uses integration on one period. The zero mean
makes the two endpoint values agree, so the second identity also
holds across the seam in distributions. Thus $L\in H^r$.
Since $\Theta_\alpha=\mu/a$ is bounded away from zero and the lift
has increment $2\pi$, the map $(\alpha,\psi)\mapsto(\Theta,\psi)$
is a degree-one diffeomorphism of the strip. Its inverse
$Q(\theta,\psi)=(\mathcal A(\theta,\psi),\psi)$ has $H^r$ periodic
displacement by the inverse argument with $m=r$.

\emph{Initial constraints.}
Put $Z=Y\circ Q$. The composition bounds give $X_0,U_0,B_0\in H^r$.
Differentiating $\Theta(\mathcal A(\theta,\psi),\psi)=\theta$ with
respect to $\theta$ gives $\Theta_\alpha(\mathcal A,\psi)\mathcal A_\theta=1$,
and since $\Theta_\alpha=\mu/a$ we obtain
$\mathcal A_\theta=(a\circ Q)/\mu$. By the chain rule and
$d\iota(\epsilon_b H)=\epsilon_b b_s$,
\begin{align*}
 \mu X_{0,\theta}
 &=\mu\bigl(\partial_\alpha(\iota\circ Y)\circ Q\bigr)\mathcal A_\theta
  =\bigl(d\iota(a Y_\alpha)\bigr)\circ Q
  =\bigl(d\iota(\epsilon_b H)\bigr)\circ Z
  = B_0,\\
 J_0&=(D\circ Q)\mathcal A_\theta
  =\frac{(D\circ Q)(a\circ Q)}{\mu}=\frac{c_\Phi}{\mu}.
\end{align*}
Thus $J_0\ge c_\Phi/\sup\mu>0$, while the identity
$X_{0,\theta}=B_0/\mu$ gives the full $H^r$ bound for this derivative.
The lower trace traverses the wall once with speed at least
$c_0/\sup\mu$. Both terminal fields are tangent there, so
$U_0\cdot B_0^\perp=0$. In local physical coordinates the Piola
identity gives $\operatorname{div}(P_0U_0)=-J_0((\operatorname{div}u_s)
\circ Z)=0$. Also $P_0 B_0=\mu J_0 e_\theta=c_\Phi e_\theta$.
In particular the strip solution of \eqref{e:exact} satisfies
\[
 PB=\mu J e_\theta=c_\Phi e_\theta,\qquad \mathcal DB=0
\]
at all construction times. This uses $J=J_0$ at the fixed point.
All changes of variables above use the diffeomorphism $Z$ onto
$S$ or individual physical patches. The two lifts are still
distinct in the strip, where their pairing is $Z^{-1}\mathcal M Z$.
\end{proof}

\begin{proposition}[Nonemptiness of the terminal data class]
	\label{P:example}
	The class \eqref{e:terminal-hyp} contains smooth data with a straight contact arc of positive length and a smooth fixed lower wall.
\end{proposition}
\begin{proof}
	Above the maximum wall height, take a horizontal periodic upper boundary, form an inward rectangular indentation of width $2a$ centered at $x=0$ ($0<a<\pi/4$), and round its four corners smoothly away from the middle portions of the vertical sides (for instance, replacing each right angle by a unit-speed arc whose signed turning rate is a smooth bump supported away from the ends with integral $\pm\pi/2$, trimming each adjacent segment by the corresponding tangent projection of the displacement). The resulting embedded annulus has a height interval $I$ where its two sides are $x=\pm a$ and the vacuum slot is $|x|<a$, with its base above the wall.

	Taking this compact annulus as the parameter surface $S$, choose a smooth function $0\le p(y)\le 1$ supported in $I$ and equal to $1$ precisely on a closed subinterval of positive length, together with a smooth nonincreasing cutoff $0\le\chi\le 1$ on $[0,\infty)$ equal to $1$ near $0$ and $0$ for $d\ge a$. On each fluid side in $I$, define the map
	\[
	(x,y)=(\pm(a+d),y)\ \longmapsto\
	\bigl(\pm(a+d-a p(y)\chi(d)),y\bigr),\qquad 0\le d\le a,
	\]
	and leave all other points fixed. Its horizontal derivative $1-a p(y)\chi'(d)\ge 1$ is positive, so this defines a smooth immersion. The two sides meet precisely where $d=0$ and $p(y)=1$, while strict monotonicity on each side and the fixed $y$-coordinate preclude any other self-intersection. In rotated coordinates, the two opposite graphs satisfy the ordering $f_+^0\ge f_-^0$ through both endpoints.

	Let $Y$ be a positively oriented smooth annular chart obtained by composing a smooth parameterization of the embedded annulus with this immersion, with $D=\det\nabla Y$ and $\bar D(\psi)=(2\pi)^{-1}\int_0^{2\pi}D\,d\alpha$. Letting $\mathcal A(\cdot,\psi)$ denote the inverse of $\theta=\bar D^{-1}\int_0^\alpha D(z,\psi)\,dz$, we have
	\[
	 \mathcal A_\theta=\frac{\bar D(\psi)}{D(\mathcal A(\theta,\psi),\psi)},
	 \qquad
	 \det\nabla(Y\circ(\mathcal A,\psi))
	     =D(\mathcal A,\psi)\mathcal A_\theta=\bar D(\psi),
	\]
	so the field $b_s(Y)=\bar D Y_\alpha/D$ is divergence-free by the Piola identity, tangent to the boundaries, and $2\pi$-periodic, with $|b_s|$ bounded below by compactness. Multiplying $b_s$ by a positive smooth nonconstant function of $\psi$ preserves divergence-freeness and tangency while producing nonconstant magnetic periods. To construct $u_s$, prescribe the physical normal speeds $u_s^+\cdot N=-1$ and $u_s^-\cdot N=1$ on the two disjoint boundary lifts (equivalently, outward flux density $+1$ on both closed arcs), extend the flux density smoothly to the top circle, and adjust its total integral to zero via a bump supported away from the two arcs. Writing $g$ for the resulting outward flux density, $n_{\mathrm{out}}$ for the outward normal, and orienting arclength by $n_{\mathrm{out}}^\perp$, the zero mean yields a periodic primitive $F$ with $\partial_\ell F=-g$. Extending $F$ into a collar on $S$ via a cutoff vanishing near the wall, the field $u_s=(\nabla F)^\perp$ belongs to $H^r(S)$, is divergence-free and tangent to the wall, and satisfies $u_s\cdot n_{\mathrm{out}}=-\partial_\ell F=g$.
\end{proof}

\subsection{Opening the two boundary sheets}
\label{S:opening}

Write $X_0=\iota\circ Z$ as in Lemma~\ref{L:chart}. The set of
coincident ordered pairs off the diagonal is the graph of
$Z^{-1}\mathcal M Z$ and its transpose. It is compact and disjoint
from the diagonal because the two label arcs are compact and
disjoint. In this subsection
we use strip labels for both banks, including their extensions past
the endpoints. The initial construction velocity satisfies
$(U_0^+-U_0^-)\cdot N\ge a_0$ by \eqref{e:terminal-hyp}.
All local distances and graph coordinates use lifts in a single
Euclidean patch of the cylinder.

\begin{lemma}[Uniform opening on the closed strip]
\label{L:opening}
Let $X\in C^1([0,T_0];C^1(\overline\Sigma))$ start at $X_0$
with $X_\rho(0)=U_0$. On a finite family of fixed graph intervals
covering the contact arc, the gap satisfies, for some $0<T\le T_0$,
\begin{equation}
 f_+(\rho,x)-f_-(\rho,x)
 \ge f_+^0(x)-f_-^0(x)+\tfrac34 a_0\rho
 \qquad (0\le\rho\le T).
 \label{e:open}
\end{equation}
The maps $X(\rho)$ are embeddings of the closed strip for
$0<\rho\le T$. If $X_j\to X$ in $C^1([0,T];C^1)$ and $X_j(0)$
are embeddings, then for all sufficiently large $j$ the maps
$X_j(\rho)$ are embeddings throughout $[0,T]$, and
\begin{equation}
 f_{+,j}(\rho,x)-f_{-,j}(\rho,x)
 \ge f_{+,j}(0,x)-f_{-,j}(0,x)+\tfrac12 a_0\rho .
 \label{e:open-family}
\end{equation}
\end{lemma}
\begin{proof}
Fix an ordered pair of distinct coincident labels. In the coordinates
of Section~\ref{S:terminal-data}, write the two boundary restrictions
as $(\xi_\pm(\rho,z),y_\pm(\rho,z))$, where $z$ is a local label.
The derivatives $\partial_z\xi_\pm$ are bounded away from zero on
smaller closed intervals about the two labels. The images of their
interiors contain a common closed $x$-interval about the contact
point, with a positive margin at each end. This remains true for
small times and all sufficiently close maps. At an endpoint of the
arc we use the extended parameter intervals on both banks.

Write $z_\pm(\rho,x)$ for the inverse horizontal labels. The graphs
$f_\pm=y_\pm(\rho,z_\pm(\rho,x))$ satisfy
\begin{equation}
 \partial_\rho f_\pm
 =(\partial_\rho y_\pm)(\rho,z_\pm)
    -\partial_x f_\pm\,(\partial_\rho\xi_\pm)(\rho,z_\pm).
 \label{e:graph-speed}
\end{equation}
At initial contact the two slopes coincide, since their difference
is the derivative of a nonnegative gap at an interior minimum of
the extended interval. For common slope $m$, the initial gap speed is
\[
 (U_0^+-U_0^-)\cdot(-m,1)
 =\sqrt{1+m^2}\,(U_0^+-U_0^-)\cdot N\ge a_0 .
\]
By continuity it is possible to choose the interval and time so that
the speed is at least $3a_0/4$ everywhere on this rectangle, including
the portion beyond an endpoint. Integration proves \eqref{e:open}.
The inverses converge uniformly under the stated perturbations by
the lower bound on $|\partial_z\xi_\pm|$. Formula \eqref{e:graph-speed}
then gives uniform convergence of the graph speeds, yielding
\eqref{e:open-family}.

To see that the graph comparison separates entire sheets, use an
inward collar coordinate $d\ge0$ on each label patch. For fixed $d$
invert the horizontal coordinate as above and differentiate the
height at fixed $x$. The result is
\[
 \left.\partial_d y\right|_x
   =\frac{\xi_z y_d-\xi_d y_z}{\xi_z}.
\]
At the central labels this is strictly positive on the plus patch
and strictly negative on the minus patch. After shrinking, the signs
and a uniform lower bound on the absolute value persist on both
collars. On smaller common intervals the collars therefore contain
vertical one-sided strips of a fixed thickness $\delta_*>0$ adjacent to
their graphs. This construction applies to $X$ and to all large $j$.
Choose smaller open label neighborhoods with projections inside
the common interval. Their images lie on their prescribed sides.
For the approximations at time zero, a negative gap could have
magnitude only $o(1)$, since the limiting gap is nonnegative.
Such a reversal of size less than $\delta_*$ would overlap the two interior
strips. Equality would identify two boundary labels. Initial
embeddedness excludes both cases. The gap is consequently positive
for the approximations throughout the interval.

Near the diagonal of $\overline\Sigma^2$, choose convex coordinate
patches (half-patches at the boundary) and fix the matrix $D X_0$
at the center of each. Denote this matrix by $A$ and its least
singular value by $\sigma_*>0$. For small patches, small time and
large $j$, either map $F=X(\rho)$ or $F=X_j(\rho)$ satisfies
$\|DF-A\|_\infty\le\sigma_*/2$. Integration along the label segment gives
\[
 |F(a)-F(b)|\ge |A(a-b)|-\tfrac12\sigma_*|a-b|
                 \ge\tfrac12\sigma_*|a-b|.
\] We take the image patches small
enough to lie in a single cylinder lift. The diagonal and the set
of paired bank labels are compact. Finitely many diagonal patches
and products of the opposite neighborhoods above cover their union,
in both orders. Use the smallest of the associated times and the
largest index threshold. On the compact complement the initial
cylinder distance between images has a positive minimum, preserved
by uniform closeness after a further common time restriction.
This proves injectivity. Full rank persists by $C^1$ closeness,
and compactness gives the asserted embeddings.
\end{proof}

\begin{lemma}[First intersection along the current normal]
\label{L:normal-width}
Suppose in addition that $X_0$ is $C^2$ and
$X(\rho)=X_0+\rho U_0+O(\rho^2)$ in $C^1$. For either contact label
the ray in the current unit normal direction into the gap first
meets the opposite bank at distance
\begin{equation}
 w_\pm(\rho)=\rho\,(U_0^+-U_0^-)\cdot N+O(\rho^2),
 \label{e:normal-width}
\end{equation}
uniformly over the paired labels of the closed arc. In particular
$w_\pm(\rho)\ge a_0\rho/2$ for all sufficiently small $\rho>0$.
\end{lemma}
\begin{proof}
Let $\ell$ be the starting label on the plus bank and $z_0$ its
paired label. Write $N_+(\rho,\ell)$ for the unit normal into the
plus fluid, so $N_+(0,\ell)=N$. In the extended intervals solve
\[
 X_-(\rho,z)-X_+(\rho,\ell)+wN_+(\rho,\ell)=0 .
\]
At $(0,z_0,0)$ the columns in $(z,w)$ are the nonzero opposite
tangent and $N$. Their inverse matrix is uniformly bounded by
compactness. The implicit function theorem on finitely many patches
gives a unique local branch with $|z-z_0|+|w|\le C\rho$,
also when $z_0$ is an endpoint of the contact interval. Here the
normal is $C^1$ in time, and the theorem can be applied with $\ell$
as a continuous parameter. Taylor expansion in $z$ at time zero,
$U_0\in C^1$ and $N_+(\rho,\ell)=N+O(\rho)$ give
\[
 (z-z_0)\partial_z X_-(0,z_0)
 +\rho(U_0^--U_0^+)+wN=O(\rho^2).
\]
Projection onto $N$ proves \eqref{e:normal-width}. Starting on
the minus bank reverses both the velocity difference and the normal.

For the first-intersection assertion, suppose there are earlier
boundary hits along a sequence $\rho_k\downarrow0$. Their distances
are $O(\rho_k)$. Pass to limits of the starting and hit labels.
The limiting hit is either the paired label or the starting label
by the coincidence hypothesis. The first case contradicts local
uniqueness for the opposite-bank equation. In the second case the
same equation with the starting bank in both slots has the unique
nearby solution $z=\ell$, $w=0$, again by tangent-normal
invertibility. This rules out any earlier positive hit, including
one on another boundary component. The ray initially leaves the
fluid, so the entire intervening segment lies in the gap.
\end{proof}

\subsection{The terminal pressure on the resolved annulus}

\begin{lemma}[Pressure at construction time zero]
\label{L:terminal-pressure}
Let $q$ be the pressure of Theorem~\ref{T:fixed-point} with the data
of Lemma~\ref{L:chart}. The limiting physical pressure
$p_s=q(0)\circ Z^{-1}$ on $S$ belongs to $H^{r+1}(S)$. It solves
\begin{equation}
 \begin{aligned}
 \Delta p_s
   &=\operatorname{tr}\bigl((\nabla b_s)^2-(\nabla u_s)^2\bigr)
      &&\text{in } S,\\
 p_s&=0 &&\text{on the upper circle},\\
 \partial_\nu p_s
   &=\kappa\bigl((b_s\cdot\tau)^2-(u_s\cdot\tau)^2\bigr)
      &&\text{on the wall},
 \end{aligned}
 \label{e:terminal-pressure}
\end{equation}
where $\nu$ points into the fluid at the wall. The upper normal
derivative is in $H^{r-1/2}$ both in arclength and in magnetic labels.
\end{lemma}
\begin{proof}
By Theorem~\ref{T:frozen}, applied at the fixed point,
$q(0)$ solves \eqref{e:weak} at zero and is the strong $H^r$ limit
of $q(\rho)$ as $\rho\downarrow0$. Thus $p_s\in H^r(S)$ by
Lemma~\ref{L:chart}. In the
following calculation, matrices of field derivatives have physical
components as rows and label derivatives as columns. Write $P_\rho(0)$ for the derivative in construction time. Differentiating
$P=JM$ using $J_\rho=0$ and $M_\rho=-M F_\rho M=-M(\nabla U)M$, and using
$U_0=-u_s\circ Z$ (so $(\nabla u_s)\circ Z=-(\nabla U_0)M_0$ by the chain rule),
we obtain
\begin{align*}
 P_\rho(0)&=-J_0 M_0(\nabla U_0)M_0,\\
 f(0)&=P_\rho(0)\diamond\nabla U_0
     =\operatorname{tr}\bigl(P_\rho(0)\nabla U_0\bigr)
     =-J_0\operatorname{tr}\bigl((\nabla U_0 M_0)^2\bigr)
     =-J_0\bigl[\operatorname{tr}((\nabla u_s)^2)\bigr]\circ Z.
\end{align*}
Since $\mu\partial_\theta B_0=\bigl((b_s\cdot\nabla)b_s\bigr)\circ Z$
(the two factors of $\epsilon_b$ canceling) and
$\operatorname{div}((b_s\cdot\nabla)b_s)=\operatorname{tr}((\nabla b_s)^2)$
whenever $\operatorname{div}b_s=0$, the Piola identity gives
\[
 \operatorname{div}K(0)=
 J_0\bigl[\operatorname{tr}((\nabla b_s)^2)\bigr]\circ Z,\qquad
 \operatorname{div}(C(0)\nabla q(0))=J_0(\Delta p_s)\circ Z.
\]
The volume equation in \eqref{e:terminal-pressure} now follows from
$\operatorname{div}(C\nabla q)=f+\operatorname{div}K$.

Orient the wall so that $\tau^\perp=\nu$ points inward.
The wall flux in \eqref{e:weak} uses $P_0^Te_\psi=\lambda\nu$.
Dividing $(P_0 M_0^T\nabla q(0)-K(0))\cdot e_\psi=g(0)$ by
$\lambda$ gives, with the traces written in physical variables,
\[
 \partial_\nu p_s-\nu\cdot(b_s\cdot\nabla)b_s
 = U_0\cdot\nu_\rho(0) .
\]
On $\Gamma_w$, tangency $b_s=(b_s\cdot\tau)\tau$ and $\partial_\tau\tau=\kappa\nu$
yield $(b_s\cdot\nabla)b_s=(b_s\cdot\tau)\partial_\tau\bigl((b_s\cdot\tau)\tau\bigr)
=\frac12\partial_\tau((b_s\cdot\tau)^2)\tau+\kappa(b_s\cdot\tau)^2\nu$,
so $\nu\cdot(b_s\cdot\nabla)b_s=\kappa(b_s\cdot\tau)^2$. Likewise,
$v=U_0\cdot\tau=-(u_s\cdot\tau)\circ Z$ and $\nu_\rho=-\kappa v\tau$ give
$U_0\cdot\nu_\rho(0)=-\kappa v^2=-\kappa(u_s\cdot\tau)^2$. This proves the wall
boundary condition in \eqref{e:terminal-pressure}. The prescribed upper trace of $q(0)$
gives zero Dirichlet data on each lift separately.

The volume source is in $H^{r-1}$ by multiplication, and the wall
datum is in $H^{r-1/2}$ by the trace theorem. On $S$ each boundary
patch meets just one boundary component. Flatten each such
patch in the $C^{r+3}$ physical atlas and write $v$ for the local
pressure. The resulting divergence-form equation has uniformly
elliptic $C^{r+1}$ coefficients, source in $H^{r-1}$, and either
homogeneous Dirichlet data or conormal data in $H^{r-1/2}$.
With a cutoff on a smaller patch, the tangential energy argument
of \eqref{e:pressure-tangential} at order $r$ bounds
$\nabla\partial_{\mathrm{tan}}^r v$ in $L^2$. Indeed, the coefficient
commutators use at most $r$ derivatives of $v$, one tangential
derivative on the volume source is transferred to the test function,
and the differentiated conormal data pair in
$H^{-1/2}\times H^{1/2}$. Equivalently, localizing $v$ adds first
derivatives of $v$ to the source and a smooth multiple of its trace
to the conormal data, both at the stated orders. These estimates
follow first for tangential difference quotients, as in
Lemma~\ref{L:pressure}. Solve the equation for the second normal
derivative and differentiate up to $r-1$ times. At total order $r+1$
the other second-order terms have fewer normal derivatives, so
induction recovers all of $H^{r+1}$. Interior patches use ordinary
difference quotients. A finite cover gives the claim on $S$.

Taking the trace of the gradient gives the upper normal derivative
in $H^{r-1/2}$. The arclength map from magnetic labels has derivative
$|X_{0,\theta}|$ on the upper circle, bounded away from zero and in
$H^{r-1/2}$. Its pullback preserves $H^{r-1/2}$: for the half-order
seminorm this follows by bi-Lipschitz change of variables in the
double integral, and the higher orders follow by the chain rule
and multiplication by the arclength derivative. All estimates are
carried out on the resolved surface $S$, including at both endpoints of
the contact arc.
\end{proof}

\subsection{Time reversal and the physical solution}
\begin{proof}[Proof of Theorem~\ref{T:main}]
Apply Lemma~\ref{L:chart} and Theorem~\ref{T:fixed-point} with
construction time $\rho$. Since $X_\rho=U\in C^1([0,T];H^{r-1})$ and
$X(\rho)-X_0-\rho U_0=\int_0^\rho(\rho-z)U_\rho(z)\,dz$,
estimates \eqref{e:radius}--\eqref{e:timelow} give
\[
 \|X(\rho)-X_0-\rho U_0\|_{H^{r-1}}\le C\rho^2,\qquad
 \|X(\rho)-X_0\|_{H^r}+\|B(\rho)-B_0\|_{H^{r-1}}\le C\rho.
\]
In dimension two $H^{r-1}\hookrightarrow C^1$ and
$H^r\hookrightarrow C^2$ for $r\ge4$. Shrinking $T$ gives
$|B|\ge c_0/2$. Lemmas~\ref{L:opening} and \ref{L:normal-width}
give embedded annuli at $0<\rho\le T$. Since $U_0=-u_s\circ Z$,
\eqref{e:normal-width} gives the stated expansion and lower bound
along both current normals.

For $0\le t<T$ put $\rho=T-t$ and define
\[
 \Omega(t)=X(\rho,\Sigma),\qquad
 (u,b,p)(t,X(\rho,a))=(-U,\epsilon_b B,q)(\rho,a).
\]
Along the trajectory $t\mapsto X(T-t,a)$, we have
$\partial_t X(T-t,a)=-U(T-t,a)=u(t,X(T-t,a))$, so material time
differentiation $\partial_t+u\cdot\nabla$ corresponds to $-\partial_\rho$,
while $\mu X_\theta=B$ gives
$(b\cdot\nabla)(f\circ X^{-1})\circ X=\epsilon_b\mu\partial_\theta f$
and $(\nabla p)\circ X=M^T\nabla q$. Differentiating the definitions of
$u$ and $b$ in $t$ and substituting \eqref{e:exact} therefore yields
\begin{align*}
 (\partial_t u+u\cdot\nabla u)\circ X
 &=-\partial_\rho(-U)=U_\rho=\mu B_\theta-M^T\nabla q
  =(b\cdot\nabla b-\nabla p)\circ X,\\
 (\partial_t b+u\cdot\nabla b)\circ X
 &=-\partial_\rho(\epsilon_b B)=-\epsilon_b B_\rho=-\epsilon_b\mu U_\theta
  =(b\cdot\nabla u)\circ X.
\end{align*}
Both divergence constraints in \eqref{e:physical-mhd} follow from
$\mathcal D U=0$ and $\mathcal D B=\mu\partial_\theta J_0=0$. The chart
transports the top boundary, where $B=\mu X_\theta$ and $q=0$.
Both fields are tangent to the fixed wall. This proves
\eqref{e:physical-bc} with zero exterior field.

Each physical derivative pulls back to $M_{ai}\partial_a$, summed
over $a$. Since $H^{r-1}$ multiplies $H^j$ for $0\le j\le r-1$,
iteration and change of variables with $J=J_0$ give the uniform
physical $H^r$ bounds independently of the gap. Strong continuity of
$U$, $B$, and $q$ in Theorem~\ref{T:fixed-point}, together with the
fixed-strip trace theorem, gives the convergence in $H^r$ of the
material velocity, magnetic field, and total pressure, as well as the
$H^{r-1/2}$ convergence of the one-sided field traces. On the upper
circle, the identity $X_\theta=B/\mu$ bounds the boundary derivative in
$H^{r-1/2}$ by the trace theorem, and this derivative converges in
$H^{r-1/2}$ by the strong continuity of $B$ in $H^r$. Since $X\in C^1([0,T];H^r)$,
the boundary trace (and hence the zero mode of its periodic displacement)
converges in $H^{r-1/2}$ as well; together these give convergence of the
free boundary in $H^{r+1/2}$, and the parameterization stays regular since
$|X_\theta|\ge c_0/(2\sup\mu)$.
The limiting chart $X_0=\iota\circ Z$, with $Z$ given by Lemma~\ref{L:chart}, gives exactly the prescribed arc. Finally
Lemma~\ref{L:terminal-pressure} identifies the pressure limit and its
normal derivative on the resolved boundary.
\end{proof}

\section{Stability under opening of the terminal annulus}
\label{S:approx}

Fix the data of Theorem~\ref{T:main}, including the resolved surface $S$. Let $\iota_j:S\to\mathbb S^1\times\mathbb R$ be embeddings sharing the lower trace of $\iota$, with their interiors above the wall and
\[
\eta_j=\|\iota_j-\iota\|_{C^{r+2}(S)}\longrightarrow 0,
\]
using consistent periodic lifts for the difference. Denote the pulled-back Euclidean area forms by $\omega_j$ and $\omega$, and let $V,H$ be the vector fields on $S$ projecting by $d\iota$ to $u_s,b_s$. Put
\begin{equation}
	V_j=\lambda_j V,\qquad H_j=\lambda_j H,\qquad
	\lambda_j=\frac{\omega}{\omega_j}.
	\label{e:piola-transport}
\end{equation}
The pushforwards of $V_j,H_j$ by $\iota_j$ prescribe the terminal velocity and magnetic field. At construction time zero, we reverse the velocity and orient the magnetic field as in Lemma~\ref{L:chart}. Their flux forms match those on the resolved annulus since $\mathbf i_{V_j}\omega_j=\mathbf i_V\omega$ and $\mathbf i_{H_j}\omega_j=\mathbf i_H\omega$. Exterior differentiation shows that both transported fields are divergence-free, while multiplication by the positive ratio $\lambda_j$ preserves tangency, nonvanishing of the magnetic field, and the normalized magnetic flux function. We take $j$ large enough
that $\iota_j$ preserves the chosen orientation. Set $Z_j=Y\circ Q_j$,
where $Y$ is the transverse chart in Lemma~\ref{L:chart} and $Q_j$
is the inverse of the normalized angle for the transported field.
Use the same origin $\alpha=0$ on every flux circle for all $j$.
This fixes the identification used below, including the labels
of both banks.

\subsection{Common interval and comparison in magnetic labels}

\begin{theorem}[Uniform solutions from opened data]
	\label{T:approx}
	Under \eqref{e:piola-transport}, the opened data yield solutions on a common construction-time interval $[0,T]$ for all sufficiently large $j$. The fluid domains remain embedded throughout $[0,T]$.
	The physical velocities and magnetic fields have uniform $H^r$
	bounds and $|b_j|\ge c_0/2$. The upper boundary parameterizations are
	uniformly bounded in $H^{r+1/2}$ in the displacement convention.
	On the graph intervals of Lemma~\ref{L:opening} the gaps satisfy
	\eqref{e:open-family}. In these magnetic labels,
	\begin{equation}
		\|(X_j-X,U_j-U,B_j-B,q_j-q)\|_{C H^{r-1}}\le C\eta_j,
		\label{e:rate}
	\end{equation}
	where $(X,U,B,q)$ denotes the strip solution of Theorem~\ref{T:main}
	prior to time reversal. Moreover, for each $0<\delta<1$, the left-hand side of \eqref{e:rate} in $C H^{r-\delta}$ is bounded by $C_\delta\eta_j^\delta$.
\end{theorem}
\begin{proof}
Use the transverse chart $Y$ of Lemma~\ref{L:chart} for all $j$.
The common flux form gives the same $\varphi$, sign $\epsilon_b$ and
constant $c_\Phi$. Write $Y^*\omega_j=D_j\,d\alpha\wedge d\psi$.
Then $D_j=D/(\lambda_j\circ Y)$ and
$a_j=(\lambda_j\circ Y)a$, so $a_jD_j=c_\Phi$.
The positive area densities and the $C^{r+2}$ convergence imply
$\|\lambda_j-1\|_{C^r(S)}\le C\eta_j$. Hence
$\|a_j-a\|_{H^r}\le C\eta_j$ and $a_j$ stays uniformly positive.
The averaging
and periodic integration bounds of Lemma~\ref{L:chart}, together with
$\Theta_{j,\alpha}=\mu_j/a_j$, give
\begin{equation}
 \|\mu_j-\mu\|_{H^r(-1,0)}
 +\|\Theta_j-\Theta\|_{H^r}
 +\|\partial_\alpha(\Theta_j-\Theta)\|_{H^r}
 \le C\eta_j .
 \label{e:angle-stability}
\end{equation}
Here and below, differences of horizontal maps use their lifts.
The inverse maps $Q_j=(\mathcal A_j,\psi)$ have uniformly bounded
$H^r$ displacements, with $\partial_\theta\mathcal A_j$ uniformly
bounded above and away from zero. The interpolants
$Q_{j,z}=(\mathcal A+z(\mathcal A_j-\mathcal A),\psi)$ for $0\le z\le1$
have the same bounds. Subtracting the inverse identities
$\Theta_j(\mathcal A_j,\psi)=\theta=\Theta(\mathcal A,\psi)$ gives
$\Theta_j(\mathcal A_j,\psi)-\Theta_j(\mathcal A,\psi)=(\Theta-\Theta_j)(\mathcal A,\psi)$,
and applying the fundamental theorem of calculus in $\alpha$ along
$Q_{j,z}$ yields
\[
 (\mathcal A_j-\mathcal A)
 \int_0^1(\partial_\alpha\Theta_j)\circ Q_{j,z}\,dz
   =(\Theta-\Theta_j)\circ Q .
\]
The integral is bounded below by a positive constant. Since
$\partial_\alpha\Theta_j$ itself is uniformly bounded in $H^r$,
the composition argument of Lemma~\ref{L:chart} bounds the integral
and its reciprocal in $H^r$. Thus
$\|\mathcal A_j-\mathcal A\|_{H^r}\le C\eta_j$.

For $m=r-1$ or $m=r$ and $G\in H^{m+1}$, the identity
\[
 G\circ Q_j-G\circ Q=(\mathcal A_j-\mathcal A)
 \int_0^1(\partial_\alpha G)\circ Q_{j,z}\,dz
\]
gives a bound of $C\eta_j\|G\|_{H^{m+1}}$ in $H^m$ by density,
uniform composition and multiplication. For chart components with
nonzero winding one applies the identity to the periodic displacement
and adds the affine part. Apply it with $m=r$ to $\iota\circ Y$,
and with $m=r-1$ to the two $H^r$ terminal fields in the $Y$ chart.
Before composing with $Q_j$, the chart and field expressions change
by $O(\eta_j)$ in $H^r$. For instance the velocity difference on $S$
before sign reversal is
$(\lambda_j d\iota_j-d\iota)V$, with the coefficient $O(\eta_j)$
in $C^r$. The magnetic field obeys the same estimate. Consequently
\[
 \|X_{0,j}-X_0\|_{H^r}
 +\|(U_{0,j}-U_0,B_{0,j}-B_0)\|_{H^{r-1}}\le C\eta_j .
\]
This gives $I\le C\eta_j$, with uniform $H^r$ bounds on the
individual fields. By \eqref{e:flux-jacobian},
$\mu_j\,\partial_\theta X_{0,j}=B_{0,j}$ and $J_{0,j}=c_\Phi/\mu_j$
with a uniform positive lower bound. The wall and divergence
conditions follow from \eqref{e:piola-transport}. Because the uniform data bounds and nondegeneracy constants in
Section~\ref{S:frozen} hold independently of $j$, Theorem~\ref{T:fixed-point}
provides a common existence time $T>0$ on the strip, and Corollary~\ref{C:dep}
yields \eqref{e:rate}; interpolation with the uniform $H^r$ bounds gives the
$C H^{r-\delta}$ rate.

Since $X_{j,\rho}=U_j$ and $X_\rho=U$, the embedding $H^{r-1}\hookrightarrow C^1$ yields
\[
 \|X_j-X\|_{C^1([0,T];C^1(\overline\Sigma))}\le C\eta_j .
\]
Each $X_j(0)=\iota_j\circ Y\circ Q_j$ is embedded. Hence
Lemma~\ref{L:opening}, with one common time restriction, proves
embeddedness including time zero and \eqref{e:open-family}, even
when the initial positive gaps tend to zero. Choosing the index
threshold so that $\|B_{0,j}-B_0\|_\infty\le c_0/4$, and $T$ so
that $\|B_j(\rho)-B_{0,j}\|_\infty\le c_0/4$ by
\eqref{e:timelow}, gives the stated magnetic lower bound.
The uniform physical $H^r$ estimates follow by the change of
variables in Theorem~\ref{T:main}. On the upper circle,
$X_{j,\theta}=B_j/\mu_j$ bounds the derivative in $H^{r-1/2}$,
and the strip bound controls the mean displacement. Time
reversal gives embedded approximating solutions through the time
at which the limiting surface self-intersects.
\end{proof}

\begin{corollary}[Existence of opened approximations]
\label{C:opened}
For every resolved immersion of Theorem~\ref{T:main}, there are
embeddings as in Theorem~\ref{T:approx} with
$\eta_j=O(\varepsilon_j)$ for any sufficiently small sequence
$\varepsilon_j\downarrow0$.
\end{corollary}
\begin{proof}
The inward normals on the two lifts have difference $2N$ on
the contact arc. Approximate them uniformly on extended arcs by
smooth vector fields and extend with cutoffs to disjoint collars
in $S$ away from the wall. The flat cylinder admits a common
parallel frame for these vectors. Choose the approximation close
enough that the resulting displacement $A$ satisfies
$(A^+-A^-)\cdot N\ge1$ on the entire arc. Set
$\iota_\varepsilon=\iota+\varepsilon A$ modulo $2\pi$ horizontally.
The wall is fixed, and the compact support of $A$ has positive
distance in the image from the wall. Thus the interior stays above
it for small $\varepsilon$. Apply the proof of Lemma~\ref{L:opening}
to $\iota_\varepsilon\circ Z$, with initial derivative $A\circ Z$
and separating constant $1$. It uses only the stated initial geometry
and the strict velocity inequality. This yields embeddings for every
sufficiently small $\varepsilon>0$. The $C^{r+2}$ distance is
$\varepsilon\|A\|_{C^{r+2}}$ in consistent lifts.
\end{proof}

\subsection{Normal distances for the opened solutions}

For each of the two closed sets of starting labels in
Lemma~\ref{L:normal-width}, identify the starting points of $X_j$ and
$X$ via their common magnetic labels on $\Gamma_f$. The opposite
endpoint of each normal segment is determined by intersection and may
vary along the opposite bank. Extend the limiting distances $w_\pm$ to
$\rho=0$ by zero.

\begin{corollary}[Stability of the first normal intersection]
\label{C:gap-stability}
Under Theorem~\ref{T:approx}, after a common reduction of $T$ and
for all sufficiently large $j$, the first positive normal distances
$w_{\pm,j}$ into the gap exist for $0\le\rho\le T$. Uniformly in
the starting label $\ell$ on either closed arc, they satisfy
\begin{equation}
 \begin{aligned}
 \|w_{\pm,j}(\cdot,\ell)-w_\pm(\cdot,\ell)\|_{C^1([0,T])}
     &\le C\eta_j,\\
 w_{\pm,j}(\rho,\ell)&\ge w_{\pm,j}(0,\ell)+a_0\rho/2,
 \qquad 0<w_{\pm,j}(0,\ell)\le C\eta_j .
 \end{aligned}
 \label{e:normal-stability}
\end{equation}
The opposite bank includes the local extensions at both endpoints.
\end{corollary}
\begin{proof}
Fix a starting bank and let $m_j(\rho,\ell)$ be the unit normal
pointing into its fluid. In the local coordinates of
Lemma~\ref{L:normal-width} solve for $(z,w)$ in
\[
 F_j(\rho,z,w)=X_{j,\mathrm{opp}}(\rho,z)
      -X_{j,\mathrm{start}}(\rho,\ell)+w m_j(\rho,\ell)=0 .
\]
The corresponding limiting equation is denoted by $F=0$.
By \eqref{e:rate} and $X_{j,\rho}=U_j$ the maps $X_j-X$ are
$O(\eta_j)$ in $C^1_\rho C^1$. In particular the normals and
their time derivatives at the fixed starting labels differ by
$O(\eta_j)$, since the tangent lengths are bounded below.
Thus $F_j-F$ is $O(\eta_j)$ in $C^1$ on bounded local rectangles,
uniformly in the starting label $\ell$. Here the $C^1$ norm involves
only $(\rho,z,w)$. Here the starting magnetic label $\ell$ is held fixed
for both $X_j$ and $X$, while the opposite label $z$ varies.

At the limiting root at time zero, the columns of $D_{z,w}F$
are transverse. On smaller rectangles they and their perturbed
counterparts stay uniformly close to this invertible matrix.
The parameter-dependent implicit function theorem gives roots
$y_j=(z_j,w_j)$ and $y=(z,w)$ on a common interval, using finitely
many patches. Integrating $D_{z,w}F_j$ along the segment between
these roots gives $|y_j-y|\le C\eta_j$ by the same matrix bound.
Differentiating gives
\[
 y_j'=-[D_{z,w}F_j(\rho,y_j)]^{-1}
                  \partial_\rho F_j(\rho,y_j).
\]
Both derivatives of $F$ in this formula are uniformly Lipschitz
in $(z,w)$ since $X$ is bounded in $C^2$ in space and $U$ in $C^1$.
Comparison at the two roots gives $|y_j'-y'|\le C\eta_j$.

The limiting derivative at zero is at least $a_0$ by
\eqref{e:normal-width}. By continuity on the compact label sets
we may take $w'\ge3a_0/4$, hence $w_j'\ge a_0/2$.
At a fixed positive time in this interval $w_j>0$ for large $j$.
It cannot vanish anywhere, since the two label patches are disjoint
and $X_j$ is embedded. Integration now gives the lower bound.

Finally, if an earlier positive hit could occur for arbitrarily small common
times and arbitrarily large indices, take $j\to\infty$ and
$\rho_j\to0$ along such hits. Because any earlier hit along the same ray
has distance bounded above by $w_{\pm,j}(\rho_j,\ell)=O(\rho_j+\eta_j)$,
a subsequential limiting hit label must be either the starting label or
its partner. The uniform implicit function
neighborhoods exclude both cases, using the unique zero-distance
root on the starting bank and the root just constructed on the
opposite bank. This also covers $\rho_j=0$.
\end{proof}

\subsection{Terminal pressure in fixed surface coordinates}

For the pressures at construction time zero we compare points of
$S$ directly. Write $p_{s,j}=q_j(0)\circ Z_j^{-1}$. Let $\partial_{\mathbf n_j}p_{s,j}$
denote the physical outward normal derivative on the upper boundary
of the opened annulus, pulled back by $\iota_j$. Use the analogous
convention on the two separate lifts for $p_s$.

\begin{corollary}[Terminal pressure under flux transport]
\label{C:pressure-stability}
Under the hypotheses of Theorem~\ref{T:approx}, with $\partial_f S$
the upper circle of $S$,
\begin{equation}
 \|p_{s,j}-p_s\|_{H^{r+1}(S)}
 +\|\partial_{\mathbf n_j}p_{s,j}-\partial_{\mathbf n}p_s
    \|_{H^{r-1/2}(\partial_f S)}
 \le C\eta_j .
 \label{e:terminal-stability}
\end{equation}
\end{corollary}
\begin{proof}
Work in the fixed physical charts of $\iota$ on $S$, using one
sheet at a time. In these coordinates set
\[
 L_j=d\iota_j(d\iota)^{-1},\qquad
 d_j=\det L_j=1/\lambda_j,\qquad
 A_j=d_j L_j^{-1}L_j^{-T}.
\]
These matrices are defined in the common parallel frame of the
cylinder. We have $L_j-I,A_j-I,d_j-1=O(\eta_j)$ in $C^{r+1}$.
By \eqref{e:piola-transport}, the transported physical fields
at $\iota_j(a)$ are $\widetilde u_j=\lambda_j L_j u_s$ and
$\widetilde b_j=\lambda_j L_j b_s$ at $a\in S$.
Their differences from the original components are $O(\eta_j)$
in $H^r(S)$. The physical velocity gradient in these labels is
$(\nabla\widetilde u_j)L_j^{-1}$, with the same rule for the
magnetic gradient. Thus the volume source $F_j$ of
\eqref{e:terminal-pressure} pulled back to $S$ differs from $F$
by $O(\eta_j)$ in $H^{r-1}$. On the wall, $\iota_j$ and $\iota$ agree pointwise, so $L_j\tau=\tau$.
Since both fields are tangent there, their tangential components
are multiplied by $\lambda_j$. The curvature and inward normal
are unchanged. Hence the wall condition in \eqref{e:terminal-pressure} gives
\[
 G_j=\lambda_j^2 G,\qquad
 \|G_j-G\|_{H^{r-1/2}(\Gamma_w)}\le C\eta_j ,
\]
where the estimate follows from the $C^{r+1}$ bound on $\lambda_j-1$.

In particular $p_{s,j}\in H^r(S)$ by Theorem~\ref{T:fixed-point}
and the uniform inverse bounds for $Z_j$. The calculation of
\eqref{e:terminal-pressure} at zero uses only the solution
equations and the initial fields, so it applies to the opened
annuli as well. Changing variables to the fixed charts yields
\[
 \operatorname{div}(A_j\nabla p_{s,j})=d_j F_j,\qquad
 \nu\cdot A_j\nabla p_{s,j}=G_j\ \text{on the wall},\qquad
 p_{s,j}=0\ \text{on }\partial_f S .
\]
Indeed, since $L_j\tau=\tau$ on the wall and $\det L_j=d_j>0$,
expressing $L_j\nu=\alpha\tau+d_j\nu$ in the orthonormal frame
$\{\tau,\nu\}$ gives $L_j^T\nu\cdot\tau=\nu\cdot L_j\tau=0$ and
$L_j^T\nu\cdot\nu=\nu\cdot L_j\nu=d_j$, whence $L_j^T\nu=d_j\nu$ and
$d_j L_j^{-T}\nu=\nu$.
For $v=p_{s,j}-p_s$ and $R_j=(A_j-I)\nabla p_s$ the new volume
and inward conormal data are
\[
 d_j F_j-F-\operatorname{div}R_j,\qquad G_j-G-\nu\cdot R_j .
\]
Since $p_s\in H^{r+1}(S)$, $\|R_j\|_{H^r}\le C\eta_j$.
The two data are therefore $O(\eta_j)$ in $H^{r-1}$ and
$H^{r-1/2}$, respectively. Testing by $v$ and using its zero
upper trace gives $\|v\|_{H^1}\le C\eta_j$. The localized estimate
of Lemma~\ref{L:terminal-pressure} at successive orders
$m=1,\ldots,r$ bounds $\|v\|_{H^{m+1}}$ by a uniform constant
times $\|v\|_{H^m}$ and the data norms at orders $m-1$ and
$m-1/2$. Indeed, the cutoff terms use at most one derivative of $v$ in
the source and its trace on the wall. The fixed finite atlas,
uniform ellipticity and $C^{r+1}$ bounds of $A_j$ suffice at every
step. These bounds follow from $C^{r+2}$ control of $\iota_j$.
This establishes the first bound in \eqref{e:terminal-stability}.

On $\partial_f S$ the physical normal in the new labels is
$\mathbf n_j=L_j^{-T}\mathbf n/|L_j^{-T}\mathbf n|$ and the
physical gradient is $L_j^{-T}\nabla p_{s,j}$. The trace theorem
and the coefficient bounds give the second estimate.
\end{proof}

\bigskip
\noindent\textbf{Acknowledgments.}
The author's research was partially supported by the National Natural Science
Foundation of China (NSFC) under Grant No.~12171460 and the CAS Project for
Young Scientists in Basic Research under Grant No.~YSBR-031.

\medskip
\noindent\textbf{Data availability.} No datasets were generated or analyzed in this study.

\medskip
\noindent\textbf{Conflict of interest.} The author declares that there is no conflict of interest.

\medskip
\noindent\textbf{Disclosure on AI Use.} The author used AI tools for exploratory research and manuscript editing. The author assumes responsibility for all content.

\end{document}